\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,enumitem}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{xcolor,eso-pic}
\definecolor{slatenavy}{HTML}{4A607A}
\AddToShipoutPictureBG{\AtPageLowerLeft{\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{11mm}){\color{slatenavy}\rule{1.3mm}{1.3mm}}\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{\dimexpr\paperheight-12.3mm\relax}){\color{slatenavy}\rule{1.3mm}{1.3mm}}}}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}
\hypersetup{
  pdftitle={Light Doping Splits the Hubbard Model into an Undoped Phase and a Hole-Rich Phase at Every Fixed Strong Repulsion U},
  pdfauthor={Dave Goel}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\E}{\mathbf{E}}
\newcommand{\Prob}{\mathbf{P}}
\newcommand{\cC}{\mathcal{C}}
\newcommand{\cE}{\mathcal{E}}
\newcommand{\cG}{\mathcal{G}}
\newcommand{\cN}{\mathcal{N}}
\newcommand{\cU}{\mathcal{U}}
\newcommand{\sD}{\mathsf{d}}
\newcommand{\sG}{\mathsf{G}}
\newcommand{\sH}{\mathsf{H}}
\newcommand{\sh}{\mathsf{h}}
\newcommand{\sM}{\mathfrak{M}}
\newcommand{\sfF}{\mathsf F}
\newcommand{\sfM}{\mathsf M}
\newcommand{\sfN}{\mathsf N}
\newcommand{\sfO}{\mathsf O}
\newcommand{\sfV}{\mathsf V}
\newcommand{\sJ}{\mathfrak J}
\newcommand{\cY}{\mathcal Y}
\newcommand{\cD}{\mathcal D}
\newcommand{\cK}{\mathcal K}
\newcommand{\sY}{\mathsf Y}
\newcommand{\vk}{\varkappa}
\newcommand{\DD}{\mathfrak D}
\DeclareMathOperator{\Pay}{Pay}
\DeclareMathOperator{\osc}{osc}
\DeclareMathOperator{\Tr}{Tr}
\newcommand{\sm}{s_{\rm m}}
\newcommand{\sP}{s_{\rm p}}
\newcommand{\bs}{\bar s}
\newcommand{\one}{\mathbf{1}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\Cov}{Cov}
\DeclareMathOperator{\re}{Re}

\newcommand{\cR}{\mathcal{R}}

\newcommand{\sT}{\mathsf{T}}

\newcommand{\cA}{\mathcal{A}}
\title[Phase separation in the Hubbard model from zero doping on]{Light Doping Splits the Hubbard Model into an Undoped Phase and a Hole-Rich Phase at Every Fixed Strong Repulsion $U$}
\author{Dave Goel}

\begin{document}

\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25599282}{December 24, 2026, 12:06 UTC}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/RBSTR.BZKPD}{mathpreprints.org/RBSTR.BZKPD}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
We consider the Hubbard model with nearest-neighbor hopping on the square and on the simple cubic lattice, in the ground state and in the thermodynamic limit. We prove that for every fixed large repulsion $U$ the energy per site is \emph{exactly} an affine function of the density of holes on an interval $[0,\delta_U]$ with $\delta_U>0$. So a lightly doped system separates into the undoped one and a phase that is rich in holes. For the $t$-$J$ model this was proposed by Emery, Kivelson and Lin in 1990. In units of $(4/U)^{d/(d+2)}$ the length $\delta_U$ of the interval tends to a constant for large $U$, which is given explicitly in terms of the ground state energy of the undoped antiferromagnet. Let $\nu>0$, and let $U$ be large depending on $\nu$. In the ground states with a density of at most $1-\nu$ times the leading-order value of $\delta_U$, nearly all large cubes, in the mean and for a suitable position of their grid, are nearly undoped, or have a density of at least $1-\nu$ times this value, on arbitrarily large scales. In a companion paper we proved that the energy is an affine function on an interval that begins at a small positive density, and it was open if the phase with few holes has any. The difficulty is that the undoped ground state contains empty sites too, in virtual pairs with doubly occupied sites, and that no local measurement that we know tells a real hole from a virtual one without a cost per volume. Here we define the real holes by a random matching of the doubly occupied sites with empty sites. The empty sites without a partner are the real holes, and their number is always the doping. The main new tool is an operator inequality for all states: the doubly occupied sites in a random neighborhood of the real holes cost the energy $U/2$ each, with an error that is proportional to the number of the real holes and not to the volume.\footnotemark[2]
\end{abstract}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://mathpreprints.org/RBSTR.BZKPD}{mathpreprints.org/RBSTR.BZKPD} and \href{https://github.com/david44hello/paper_hubbard-model-phase-separation-from-zero-doping/tree/main/timestamps}{timestamp proofs}):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2026-12-24, 12:06 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25599282}{doi:10.5281/zenodo.25599282} (latest \href{https://doi.org/10.5281/zenodo.25599281}{25599281}) \textperiodcentered{} \href{https://github.com/david44hello/paper_hubbard-model-phase-separation-from-zero-doping/tree/v1}{GitHub v1}
\item \textbf{2026-12-29, 08:10 UTC} --- v2: \href{https://doi.org/10.5281/zenodo.25745051}{doi:10.5281/zenodo.25745051} \textperiodcentered{} \href{https://github.com/david44hello/paper_hubbard-model-phase-separation-from-zero-doping/tree/v2}{GitHub v2}
\end{itemize}}
\footnotetext[2]{\raggedright\urlstyle{same}\mathchardef\UrlBigBreakPenalty=10000 Lean source link (when available):\\\url{https://github.com/david44hello/paper_hubbard-model-phase-separation-from-zero-doping/tree/main/lean}}
\setcounter{footnote}{2}

\section{Introduction and results}\label{sec:results}
\subsection{The model and the results}
Let $d=2$ or $3$, let $\Lambda=(\Z/L\Z)^d$ with $L$ even, and $N=L^d$. The Hubbard model with the hopping amplitude $1$ is
\begin{equation}\label{eq:hubbard}
 H=-\sum_{\langle x,y\rangle,\sigma}\big(c^\dagger_{x\sigma}c_{y\sigma}+c^\dagger_{y\sigma}c_{x\sigma}\big)+U\sum_xn_{x\uparrow}n_{x\downarrow} .
\end{equation}
Let $E_h$ be its lowest energy with $N-h$ electrons, and
\[
 e_U(\delta)=\lim\frac{E_h-E_0+2dh}N\qquad(L\to\infty,\ h/N\to\delta) .
\]
The number $-2d$ is the lowest energy of one hole for $U=\infty$. The function $e_U$ is convex, and $e_U(0)=0$. By the symmetry between electrons and holes the same function belongs to a density $\delta$ of additional electrons, if $U$ is subtracted for each of them. If $e_U$ is linear on $[0,\delta_U]$, then a state with a density inside of this interval has the same energy per site as the undoped system and a system with the density $\delta_U$, next to each other. The density of the holes jumps from $0$ to at least $\delta_U$ as a function of the chemical potential.

Let $J=4/U$ and $R=J^{-1/(d+2)}$, let $a$ be the limit of the largest eigenvalue of $N^{-1}\sum_{\langle x,y\rangle}(\frac14-\boldsymbol S_x\cdot\boldsymbol S_y)$ for spins $\frac12$, and
\begin{equation}\label{eq:constants}
 \rho_*=\Big(\frac{ad}{2K_d}\Big)^{d/(d+2)},\qquad\kappa_d=\Big(1+\frac2d\Big)K_d\,\rho_*^{2/d},\qquad K_2=2\pi,\quad K_3=\tfrac35(6\pi^2)^{2/3} .
\end{equation}
Here $\rho_*R^{-d}=\rho_*(4/U)^{d/(d+2)}$ is the density for which free holes without spin, in a region without singlets, have the lowest energy per hole to leading order for large $U$. This energy is $-2d+\kappa_dR^{-2}$, so $\kappa_dR^{-2}$ is its part in $e_U$.
\begin{theorem}[Exact phase separation]\label{thm:main}
Let $d=2$ or $3$. For every $0<\nu<1$ there is $U_\nu$ such that for every fixed $U\ge U_\nu$ there is a number $m_U$ with
\[
 e_U(\delta)=m_U\,\delta\qquad\text{for all}\quad0\le\delta\le(1-\nu)\,\rho_*R^{-d} .
\]
\end{theorem}
\begin{corollary}[The density of the second phase]\label{cor:ends}
For large $U$ let $\delta_U$ be the largest number such that $e_U$ is linear on $[0,\delta_U]$. Then $R^2m_U\to\kappa_d$ and $R^d\,\delta_U\to\rho_*$ as $U\to\infty$. For $d=2$ this means $U^{1/2}\delta_U\to2\rho_*$.
\end{corollary}
The next theorem describes the ground states in space. For a set $B$ of sites let $\abs B-\sum_{x\in B}n_x$ be the number of the missing electrons in $B$.
\begin{theorem}[Large cubes are nearly undoped, or have at least nearly the density of the second phase]\label{thm:space}
Let $d=2$ or $3$ and $0<\nu<1$. For every fixed $U\ge U_\nu$ and every $\varepsilon>0$ there is $\ell_0=\ell_0(\nu,\varepsilon)$, which does not depend on $U$, such that for every $\ell'\ge\ell_0$ there are $\ell\in[\ell',2\ell']$ and $L_0$ with the following property. Let a torus of side $L\ge L_0$ be divided into a regular grid of cubes of side $\ell R$, up to a remainder that has at most the fraction $\varepsilon$ of the volume. In every ground state of $H$ with $N-h$ electrons, $0\le h/N\le(1-\nu)\rho_*R^{-d}$, for a suitable translation of the cubes, the expected fraction of the cubes in which the number of the missing electrons is less than $-\varepsilon\rho_*\ell^d$, or lies between $\varepsilon\rho_*\ell^d$ and $(1-\nu)\rho_*\ell^d$, is at most $\varepsilon$, and the expected fraction of the cubes in which at least $(1-\nu)\rho_*\ell^d$ electrons are missing is at least $\frac{h}{3\rho_*R^{-d}N}-\varepsilon$.
\end{theorem}
There is no upper bound for $\ell$. So the separation of the densities is seen on arbitrarily large scales. (This does not exclude finite bound clusters of holes inside of the region that is rich in holes.) No assertion about a domain diameter proportional to the system size is made.

\subsection{What the results do not say}\label{sec:notsay}
We do not compute $U_\nu$, and the theorems do not say anything about values of $U$ like $8$ or $12$, which are typical for models of the copper oxides. For such values numerical studies in two dimensions find striped states at a doping near $\frac18$ \cite{Zheng,Qin}. One study found no phase separation for $U\le12$, without excluding it completely \cite{Xu}, and another one, with a variational method and $U\le12$, found it for $U>6$ \cite{MI}. Our theorems do not decide between them. They concern much larger $U$, and densities of the order $U^{-d/(d+2)}$. They do not say that the holes form one connected region, or what its shape is. We do not prove that the undoped phase has antiferromagnetic order. For $d\ge3$ and every fixed large $U$ a proof is in the recent preprint \cite{MS}, which also treats the limit $U\to\infty$ for $d=2$. The model does not contain the Coulomb repulsion at large distances, which prevents a macroscopic separation of charges. In \cite{M} the affine piece of the energy is also proved for small perturbations of the Hamiltonian. Here we consider only the Hubbard model itself.

\subsection{Idea of the proof}\label{sec:idea}
\emph{What was known.} For the $t$-$J$ model with a small fixed $J$ the exact linearity from density zero on was proved in \cite{J} for $d=3$ and in \cite{K} for $d=2$. There the holes are counted in cubes of many scales, contours separate the full cubes from the others, and every contour costs energy. A region without holes contains no charges at all, so that its labels cost nothing. In the Hubbard model every region contains virtual pairs of an empty and a doubly occupied site. Every local function of the charge sees them with a small probability, and the labels cost a tiny energy per volume. At a fixed $U$ and a density that goes to zero this is fatal. In \cite{L} this gave an error $\exp(-U^{1/12})$. In \cite{M} the regions with few holes were not examined, and two supporting lines of the energy at positive densities were compared. This does not reach the density zero.

\emph{Real holes.} We match the doubly occupied sites with empty sites at random, with a probability proportional to the product of $(1+\text{distance})^{-3d-3}$ over all pairs, for the configuration of the whole lattice. The empty sites without a partner are the \emph{real holes}. Their number is the doping $h$ in every configuration. In the undoped state there are none, although it has many empty sites. The labels are functions of the mean number of the real holes in a cube. So they cost nothing in the undoped state (Section~\ref{sec:match}).

\emph{The price.} One hop of an empty site can change the matching far away, and then a real hole jumps. For two independent matchings of the same configuration the superposition consists of paths and cycles, and the two matchings can be exchanged on each of them without a change of the probabilities. It follows that a hop at $y$ is felt by a real hole only through a path of pairs from one to the other. Such paths contain doubly occupied sites, and they cost the energy $U$. To make this precise for \emph{every} state we remove at once all doubly occupied sites in a random set that contains the real holes. The set grows in steps. In each step all paths are added that touch it, for fresh matchings, and the number of the steps is random with a geometric law. The kinetic energy that is lost at one step is bounded by the number of the doubly occupied sites that the next step finds. As $U$ is large, the gain is larger than the loss (Section~\ref{sec:clean}).

\emph{The end.} Let $m_0$ be the slope of the energy at density zero, and $m$ the slope of a supporting line at a density near $\rho_*R^{-d}$, in scaled units. If $m_0<m$, then with the chemical potential that belongs to $m_0$ the full regions have a positive energy per volume. The regions without real holes have at least the energy of the undoped state, by a joining along their surface, and all contours have a positive energy. So at small density every real hole would cost more than $m_0$ by a fixed amount, which contradicts the definition of $m_0$. Therefore $m_0=m$, and one line supports the energy at both ends (Section~\ref{sec:end}).

\subsection{Related work}
That the holes of a lightly doped antiferromagnet gather in a phase of their own was proposed by Emery, Kivelson and Lin \cite{EKL}. See \cite{J,K,L,M} for the history of the question, for the numerical controversy about the $t$-$J$ model, for claims in the other direction, and for other rigorous results on phase separation. For models in which one kind of particles does not move, or moves much more slowly than the other, segregation away from half filling and at large repulsion was proved by Freericks, Lieb and Ueltschi \cite{FLU}, see also Ueltschi \cite{Ueltschi}. We know of no earlier proof of phase separation from density zero on for the Hubbard model with equal hopping amplitudes at a fixed repulsion. The transformation in Section~\ref{sec:circuit} is a finite version of the well-known expansion for strong coupling \cite{HarrisLange,CSO,MGY}. In \cite{L,M} a quasi-local transformation from \cite{ADHH} was used, whose range is not bounded. Here a finite range is important.

\medskip
\noindent\textbf{Notation.} $C,c>0$ are constants that depend only on $d$, unless other parameters are given. They may change from line to line.

\section{The Hamiltonian after a finite circuit}\label{sec:circuit}
\subsection{The class}\label{sec:class}
All operators act on the full Fock space of the electrons on $\Lambda=(\Z/L\Z)^d$, and \emph{$L$ is a multiple of $4$}. Since the limits $L\to\infty$ of the energies exist, this is no restriction. For a site $x$ let $\sh_x$ and $\sD_x$ be the projections onto the states in which $x$ is empty and doubly occupied, $q_x=\sh_x-\sD_x$ the charge, and for a set $S$ of sites let $q_S$, $D_S$ be the sums of $q_x$, $\sD_x$ over $S$. Let $J=4/U\le1$, $R=J^{-1/(d+2)}$ and
\begin{equation}\label{eq:H}
 \sH=UD_\Lambda+\sum_{\langle x,y\rangle}\big(V_{0,xy}-JP_{xy}\big)+\sum_SZ'_S+\sum_SZ''_S .
\end{equation}
Here $V_{0,xy}$ is the part of the hop $V_{xy}=-\sum_\sigma(c^\dagger_{x\sigma}c_{y\sigma}+c^\dagger_{y\sigma}c_{x\sigma})$ that commutes with $\sD_x+\sD_y$, and $P_{xy}$ is the projection onto the singlet of two single electrons at $x$, $y$, and zero on all other states. The sets $S$ are connected. The operators $Z'_S$, $Z''_S$ are even and self-adjoint, act on the sites of $S$ and commute with $q_S$. We assume
\begin{enumerate}[label=(Z\arabic*),leftmargin=2.8em]
\item $Z'_S=0$ if $S$ has more than three sites, $\norm{Z'_S}\le C_0J$, $Z'_S$ commutes with $D_S$, and $Z'_S=0$ on the states without a defect in $S$,
\item $Z''_S=0$ if $S$ has more than $s_0$ sites, and $\sup_x\sum_{S\ni x}\norm{Z''_S}\le\varepsilon J$,
\item the families $(Z'_S)$, $(Z''_S)$ are covariant under the translations by the vectors of $4\Z^d$.
\end{enumerate}
In \cite{M} the range of $Z''$ is not bounded, and the families are covariant under all translations. In Section~\ref{sec:period} we say why the results of \cite{M} that we use hold for the class here.

\begin{lemma}[A finite circuit]\label{lem:circuit}
There are numbers $C_0$, $s_0\ge3$, $C$, which depend only on $d$, and for $U\ge C$ a unitary operator $Y$ on the Fock space such that $YHY^*$ has the form \eqref{eq:H} with {\rm(Z1)} to {\rm(Z3)} and $\varepsilon=C/U$, \emph{with no other term}. $Y$ commutes with the number of the electrons and with the translations by the vectors of $4\Z^d$. For every function $\chi$ on $\Lambda$ with $0\le\chi\le1$ and $\abs{\chi(x)-\chi(y)}\le\Delta$ for neighbors $x,y$, and with $G=\{x:\chi(y)\ne\chi(x)\text{ for a neighbor $y$ of $x$}\}$,
\begin{equation}\label{eq:transformed}
 \Big\lVert Y\sum_x\chi(x)q_xY^*-\sum_x\chi(x)q_x\Big\rVert\le\frac CU\,\Delta\,\#G .
\end{equation}
\end{lemma}
\begin{proof}
\emph{Layers.} Let $\cA$ be a family of pairwise disjoint sets of at most $3$ sites, and for each $T\in\cA$ let $A_T$ be an even anti-self-adjoint operator that acts on the sites of $T$ and commutes with $q_T$. The operators $A_T$ commute. We call $e^A$, $A=\sum_TA_T$, a layer. If $X_S$ is an even operator that acts on the sites of $S$ and commutes with $q_S$, then only the $T$ that meet $S$ contribute, and
\begin{equation}\label{eq:layer}
 e^AX_Se^{-A}=X_S+[A,X_S]+\tfrac12\big[A,[A,X_S]\big]+X^{(3)},\qquad\norm{X^{(3)}}\le C\#S^3\sup_T\norm{A_T}^3\norm{X_S} .
\end{equation}
Each term on the right side is an even operator that acts on the union $S'$ of $S$ and of the sets $T$ that meet $S$, and commutes with $q_{S'}$. $S'$ is connected if $S$ and the $T$ are connected. \emph{So a circuit of finitely many layers maps a sum of local operators to a sum of local operators, and the size of the sets is bounded by a number that depends only on $d$. There are no tails.}

\emph{The first round.} Let $V_{\pm,b}$ be the parts of $V_b$ that change $D_b$ by $\pm1$, so $V_b=V_{0,b}+V_{+,b}+V_{-,b}$ and $V_{-,b}=V_{+,b}^*$. We write $V_0$, $V_+$, $V_-$ for the sums over all bonds. Since $L$ is even, the bonds are the disjoint union of $2d$ classes $c=1,\dots,2d$ such that the bonds of one class are disjoint. (Every bond is $\{x,x+e_i\}$ with a unit vector $e_i$, modulo $L$. Its class is given by $i$ and the parity of $x_i$.) Let
\[
 A_c=\frac1U\sum_{b\in c}(V_{+,b}-V_{-,b}),\qquad Y_1=e^{A_{2d}}\cdots e^{A_1} .
\]
Let $V_{\pm,c}$ be the sums over the bonds of the class $c$. From $[V_{\pm,c},D_\Lambda]=\mp V_{\pm,c}$ we get $[A_c,UD_\Lambda]=-(V_{+,c}+V_{-,c})$. We apply \eqref{eq:layer} to all layers and all terms of $H=UD_\Lambda+V_0+V_++V_-$. The terms of the order $1$ in $Y_1HY_1^*$ are $V_0+V_++V_--\sum_c(V_{+,c}+V_{-,c})=V_0$. The terms of the order $\frac1U$ are $\sum_c[A_c,V_0+V_++V_-]$ and those of the second order in the $A_c$ for $UD_\Lambda$, that is
\[
 -\frac12\sum_c[A_c,V_{+,c}+V_{-,c}]-\sum_{c>c'}[A_c,V_{+,c'}+V_{-,c'}] .
\]
Together they are $\sum_c[A_c,V_0]+\frac12\sum_c[A_c,V_{+,c}+V_{-,c}]+\sum_{c<c'}[A_c,V_{+,c'}+V_{-,c'}]$. We have
\[
 U[A_c,V_{+,c'}+V_{-,c'}]=\big([V_{+,c},V_{-,c'}]+[V_{+,c'},V_{-,c}]\big)+[V_{+,c},V_{+,c'}]-[V_{-,c},V_{-,c'}] .
\]
The first bracket is symmetric in $c$ and $c'$. So the terms with it add up to $\frac1{U}[V_+,V_-]$, for every order of the layers. Therefore
\begin{equation}\label{eq:round1}
 Y_1HY_1^*=UD_\Lambda+V_0+\frac1U[V_+,V_-]+B+\cR_1,
\end{equation}
\[
 B=\frac1U[V_+-V_-,V_0]+\frac1U\sum_{c<c'}\big([V_{+,c},V_{+,c'}]-[V_{-,c},V_{-,c'}]\big) .
\]
$\cR_1$ contains the terms of the third order for $UD_\Lambda$ and those of the second order for $V_0+V_++V_-$. It is a sum of local operators of the norm at most $CU^{-2}$. \emph{The operator $B$ has the size $\frac1U$, like the exchange, and it creates and annihilates one or two pairs. So one round is not enough.}

\emph{The second round.} $B$ is a sum of commutators of operators on two bonds. Commutators of disjoint bonds vanish, so $B=\sum_TB_T$ with connected sets $T$ of at most three sites. We have $B_T=\sum_{k=\pm1,\pm2}B_{T,k}$, where $B_{T,k}$ changes $D_T$ by $k$, and $B_{T,-k}=B_{T,k}^*$. Let
\[
 A'_T=\frac1U\sum_{k}\frac1kB_{T,k},\qquad\norm{A'_T}\le\frac C{U^2},\qquad[A'_T,UD_\Lambda]=-B_T .
\]
$A'_T$ is anti-self-adjoint. The sets $T$ have a diameter of at most $2$. We divide them into finitely many classes, where two sets are in the same class if they differ by a vector of $4\Z^d$. Since $4$ divides $L$, the sets of one class are disjoint, and every class gives a layer. Let $Y_2$ be the product of these layers in some order, and $Y=Y_2Y_1$. By \eqref{eq:layer} the terms of the first order for $UD_\Lambda$ cancel $B$. All other new terms have the norm at most $CU\cdot U^{-4}$ or $CU^{-2}$. So
\[
 YHY^*=UD_\Lambda+V_0+\frac1U[V_+,V_-]+\cR,
\]
where $\cR$ is a sum of local operators, on connected sets of at most $s_0$ sites, with norms that add up to at most $CU^{-2}=\frac C{4U}J$ at every site. These are the $Z''_S$.

\emph{The exchange.} We have $\frac1U[V_+,V_-]=\frac1U\sum_{b,b'}[V_{+,b},V_{-,b'}]$, and the commutator is zero if $b\cap b'=\emptyset$. On the states without a defect in $b\cup b'$ it is $-V_{-,b'}V_{+,b}$. For $b'=b$ this is $-UJP_b$. For $b'\ne b$ it is zero, because after $V_{+,b}$ the only empty and the only doubly occupied site are the ends of $b$, and $V_{-,b'}$ needs both at the ends of $b'$. So $\frac1U[V_+,V_-]+J\sum_bP_b$ is a sum of operators with (Z1).

\emph{Symmetries.} All classes are invariant under the translations by $4\Z^d$, and so are the $A_c$ and the layers of the second round. All generators commute with the number of the electrons in their sets.

\emph{The charges.} Let $Q=\sum_x\chi(x)q_x$. For a layer $e^A$ and $T\in\cA$ we choose $z\in T$. Since $A_T$ commutes with $q_T$, only $Q_T=\sum_{x\in T}(\chi(x)-\chi(z))q_x$ contributes, and
\[
 e^AQe^{-A}-Q=\sum_T\big(e^{A_T}Q_Te^{-A_T}-Q_T\big) .
\]
Each term has at most the norm $2\norm{A_T}\norm{Q_T}\le\frac CU\Delta$, and it is zero if $\chi$ is constant on $T$. If it is not zero, the connected set $T$ meets $G$. The sets $T$ are disjoint, so the norm of the sum is at most $\frac CU\Delta\#G$. For a product of layers we use $e^A(X-Q)e^{-A}+(e^AQe^{-A}-Q)$ step by step.
\end{proof}

\subsection{The period}\label{sec:period}
We use from \cite{M} the simple bounds and the comparison in Section 3, Lemma 3.1 (few doublons in a ground state), Proposition 6.1 (low joining) and Proposition 7.1 (dense joining). There the families $Z'$, $Z''$ satisfy
\[
 \sup_x\sum_{S\ni x}(\abs S^4+e^{\kappa\abs S})\norm{Z''_S}\le\varepsilon J,\qquad\kappa\le1 .
\]
This follows from (Z2) with $C\varepsilon$ in place of $\varepsilon$. It remains to see where the covariance under all translations is used in their proofs.
\begin{enumerate}[label=(\alph*),leftmargin=2em]
\item The numbers $e_0$, $a_0$ and the function $E(\rho)$ are limits of energies per site or per volume. These limits exist for a Hamiltonian with a period, and $E$ is convex.
\item Lemma 3.1 of \cite{M} is proved for one site at which the doublons are most probable. It does not use any translation.
\item The proofs of the Propositions 6.1 and 7.1 of \cite{M} use a mean over the translations of the second state $\Phi$, and no translation of the first state. We take this mean over the vectors $t\in4\Z^d$ only. Let $A^c$ be the region in which the state $\Phi$ is used. The terms of the energy, that is the bonds, the sites and the sets $S$, are divided into classes modulo $4\Z^d$. In the mean over $t$ each term of a class $\mathfrak k$ has the same mean value $\bar e_{\mathfrak k}$. Let $N_{\mathfrak k}$ be the number of the terms of the class $\mathfrak k$ in $A^c$. The number of all its terms is $4^{-d}N$, and
\[
 \Big|N_{\mathfrak k}-4^{-d}\#A^c\Big|\le C\,\#\{\text{sites at a distance of at most $C$ from the boundary of $A$}\} ,
\]
because every cell of $4^d$ sites inside of $A^c$ contains one term of the class. So the mean of the energy of $\Phi$ in $A^c$ differs from $\frac{\abs{A^c}}V\cE_\Lambda^\mu(\Phi)$ by at most $C(s_1R)^{d-1}n_O\sup_{\mathfrak k}\abs{\bar e_{\mathfrak k}}$. By \cite[(3.3)]{M} we have $\abs{\bar e_{\mathfrak k}}\le CR^{-d}$ for all classes, in the units of the energy used there. In fact, the sums over a class of the numbers $R^2\langle\sT_{xy}\rangle+CR^2\langle\sD_x+\sD_y\rangle\ge0$, $R^2U\langle\sD_x\rangle$ and $\langle\sh_x\rangle$ are at most the sums over all classes, and these are at most $CV$, while the class has $4^{-d}N=4^{-d}R^dV$ terms. For the exchange and for $Z'$, $Z''$ we have $R^2J=R^{-d}$. So the error is at most $CR^{-1}s_1^{d-1}n_O$, as in \cite{M}.
\item In the same way the mean number of the holes and of the doublons of $\Phi$ in a set near a surface, and the mean of every other nonnegative number that is used for $\Phi$ in \cite{J,K,M}, is at most $4^d$ times the one for the mean over all translations. This changes only constants.
\end{enumerate}
So all these results hold for the class of Section~\ref{sec:class}.

\section{Random matchings}\label{sec:match}
\subsection{Definitions}
A \emph{configuration} is a pair $X=(H,D)$ of finite subsets of $\Lambda$, the holes and the doublons. In the states of the Hubbard model $H$ and $D$ are disjoint. For the estimates of this section we do not assume it. The elements of $X$ are called \emph{defects}. A defect is a site together with its kind. So a hole and a doublon at the same site are two different defects, at the distance zero. $\abs H-\abs D$ is the charge. For $S\subset X$, that is, $S=(H_S,D_S)$ with $H_S\subset H$, $D_S\subset D$, we write $H(S)$, $D(S)$ for the two parts. Let $\abs{x-y}$ be the distance on the torus $\Lambda$, and
\[
 w(x,y)=(1+\abs{x-y})^{-\mathfrak a},\qquad\mathfrak a=3d+3,\qquad\text{so}\quad\sum_yw(x,y)\le C .
\]
A \emph{matching} $\pi$ of $X$ is an injective map $D\to H$. It exists if the charge is not negative. We say that $\pi$ contains the pairs $(\pi(y),y)$, $y\in D$, and call $\pi(y)$ and $y$ \emph{partners}. The holes without a partner are the \emph{marks} of $\pi$. \emph{The number of the marks is the charge, for every $\pi$.}

\emph{Seeds.} Let $\sm(x)\in[0,\frac12]$ and $\sP(x,y)\in[0,\frac12]$ be given numbers. We use two types of weights,
\[
 w_0=w,\quad z_0=1,\qquad\qquad w_1(x,y)=w(x,y)\big(1-\sP(x,y)\big),\quad z_1(x)=1-\sm(x) .
\]
For $\theta\in\{0,1\}$ the weight of a matching of $X$ and the partition function are
\[
 W_\theta(\pi)=\prod_{y\in D}w_\theta(\pi(y),y)\prod_{x\text{ mark of }\pi}z_\theta(x),\qquad Z_\theta(X)=\sum_\pi W_\theta(\pi),
\]
and $\Prob_{X,\theta}(\pi)=W_\theta(\pi)/Z_\theta(X)$. We write $\Prob_X$ for $\Prob_{X,0}$, and
\begin{equation}\label{eq:pX}
 p_X(x)=\Prob_X(x\text{ is a mark}),\qquad\sum_{x\in H}p_X(x)=\abs H-\abs D .
\end{equation}

\emph{Superposition.} Let $\pi$ and $\pi'$ be matchings of $X$ and $X'$. The graph $\cG(\pi,\pi')$ has the vertices $X\cup X'$ and the pairs of both matchings as edges, where a pair that belongs to both matchings gives two edges, one for each matching. Its connected components are paths, cycles and single points. If $\cU$ is a union of components, we can \emph{exchange} $\pi$ and $\pi'$ on $\cU$. We get matchings of $(X\setminus\cU)\cup(X'\cap\cU)$ and of $(X'\setminus\cU)\cup(X\cap\cU)$, and
\begin{equation}\label{eq:exchange}
 \text{the product $W_\theta(\pi)W_\theta(\pi')$ does not change, and the graph $\cG(\pi,\pi')$ does not change.}
\end{equation}
If $X=X'$, and if $\cU$ is a function of the graph, then the exchange preserves the law $\Prob_{X,\theta}\otimes\Prob_{X,\theta}$. This is the only property of the weights that is used again and again.

\subsection{Local changes}
Let $s_0\ge3$ be a fixed integer. All constants may depend on $d$ and $s_0$. We consider two elementary changes of a configuration $X$ of charge $\ge0$.
\begin{itemize}[leftmargin=1.6em]
\item A \emph{move}: one defect at $y$ is replaced by a defect of the same kind at $y'$, $\abs{y-y'}\le s_0$, where $X$ has no defect of this kind at $y'$. We identify the two defects.
\item An \emph{addition}: $X'=X\cup B$, where $B$ consists of $n\le s_0$ holes $h_1,\dots,h_n$ and $n$ doublons $\bar h_1,\dots,\bar h_n$ at mutual distances of at most $s_0$, and $B$ is disjoint from $X$. (So $X$ has no hole at the places $h_i$ and no doublon at the places $\bar h_i$. The other kind is allowed.) Let $\beta$ be the set of the pairs $(h_i,\bar h_i)$.
\end{itemize}
For the seeds we assume with $\mathfrak a_1=2d+2$, $\bs(x)=\sP(x,x)$ and a number $0\le\varkappa\le1$
\begin{enumerate}[label=(S\arabic*),leftmargin=2.8em]
\item $\abs{\sm(x)-\sm(x')}\le\varkappa\,\sm(x)$ for $\abs{x-x'}\le s_0$, and $\sm(x')\le C(1+\abs{x-x'})^{\mathfrak a_1}\sm(x)$ for all $x,x'$,
\item $\sP(x',y')\le C(1+\abs{x-x'})^{\mathfrak a_1}(1+\abs{y-y'})^{\mathfrak a_1}\,\sP(x,y)$ for all $x,x',y,y'$,
\item $\bs(x)+\bs(y)\le C\sP(x,y)$ and $\bs(x')\le C(1+\abs{x-x'})^{\mathfrak a_1}\,\bs(x)$ for all $x,x',y$.
\end{enumerate}
We have $\mathfrak a-\mathfrak a_1=d+1$, so $\sum_yw(x,y)(1+\abs{x-y})^{\mathfrak a_1}\le C$. \emph{Example:} for a set $\cN$ of sites
\begin{equation}\label{eq:seedN}
 \sP(x,y)=\frac12\min\Big\{1,\Big(\frac{1+\abs{x-y}}{1+\dist(x,\cN)}\Big)^{d+1}\Big\},\qquad\bs(x)=\frac12\big(1+\dist(x,\cN)\big)^{-d-1} .
\end{equation}
Every pair with a defect in $\cN$ and every pair that is at least as long as the distance of its hole from $\cN$ has $\sP\ge c$. (S2) and (S3) hold, because $1+\dist(x',\cN)\le(1+\dist(x,\cN))(1+\abs{x-x'})$.
\begin{lemma}\label{lem:local}
(a) If $X'$ is obtained from $X$ by a move, then $cZ_\theta(X)\le Z_\theta(X')\le CZ_\theta(X)$, and the weight of every matching changes at most by a factor $C$.

(b) Let $X'=X\cup B$ be an addition. There is a map $\pi'\mapsto\hat\pi'$ from the matchings of $X'$ onto those of $X$ such that every pair of $\pi'$ without a defect in $B$ is a pair of $\hat\pi'$. For every matching $\pi$ of $X$
\begin{equation}\label{eq:fiber}
 \sum_{\pi':\,\hat\pi'=\pi}W_\theta(\pi')\le C\,W_\theta(\pi) .
\end{equation}
If we sum only over the $\pi'$ in which $u\in X$ has a partner in $B$, then the factor $C$ can be replaced by
\begin{equation}\label{eq:fiberu}
 \begin{aligned}
 &C\big[w(h_1,y)+w(x,h_1)\big]&&\text{if $u$ is a defect of the pair $(x,y)$ of $\pi$},\\
 &C\,w(u,h_1)&&\text{if $u$ is a mark of $\pi$}.
 \end{aligned}
\end{equation}

(c) $cZ_\theta(X)\le Z_\theta(X\cup B)\le CZ_\theta(X)$, and $\Prob_{X\cup B,\theta}(\pi'\supset\beta)\ge c$. Given $\pi'\supset\beta$, the rest of $\pi'$ has the law $\Prob_{X,\theta}$.
\end{lemma}
\begin{proof}
(a) By (S1), (S2) and since $w(x,y)$ changes at most by the factor $(1+s_0)^{\mathfrak a}$.

(b) Consider the graph of the pairs of $\pi'$ and of $\beta$ on $X'$. Its components that meet both $X$ and $B$ are paths, in which the defects of $B$ stand in the interior. Such a path has the form $y,h_i,\bar h_i,h_k,\bar h_k,\dots,h_l,\bar h_l,x$ with a doublon $y\in X$ and a hole $x\in X$, or it begins with a mark $h_i$ of $\pi'$, and there is no $y$. In the first case we replace the pairs of $\pi'$ on the path by the pair $(x,y)$, and in the second case $x$ becomes a mark. The components in $B$ are dropped. This is $\hat\pi'$. In the first case
\[
 1+\abs{x-y}\le(1+\abs{h_i-y})+(1+\abs{x-\bar h_l})+s_0\le(2+s_0)\max(1+\abs{h_i-y},1+\abs{x-\bar h_l}),
\]
so $\min(w(h_i,y),w(x,\bar h_l))\le Cw(x,y)$ and
\begin{equation}\label{eq:twoprod}
 w(h_i,y)\,w(x,\bar h_l)\le C\,w(x,y)\,\max\big(w(h_i,y),w(x,\bar h_l)\big) .
\end{equation}
The other weights on the path are at most $1$, and the distances between the points of $B$ are at most $s_0$. The weights of the type $1$ differ from those of the type $0$ by factors between $\frac12$ and $1$. To find $\pi'$ from $\pi$, we have to choose at most $n$ pairs or marks of $\pi$ and one of at most $C$ possibilities in $B$. So the factor in \eqref{eq:fiber} is at most $C\big(1+\sum_{(x,y)\in\pi}[w(h_1,y)+w(x,h_1)]+\sum_{x\text{ mark of }\pi}w(x,h_1)\big)^n\le C$, because there is at most one hole and one doublon at every site. If $u$ has a partner in $B$, then the pair or the mark of $u$ is one of those that are chosen. This gives \eqref{eq:fiberu}.

(c) The upper bound is \eqref{eq:fiber}. The matchings $\pi'\supset\beta$ are the unions of $\beta$ with a matching of $X$, and the weight of $\beta$ is at least $c$.
\end{proof}

\subsection{A growing random set}\label{sec:chain}
Let $X$ be a configuration of charge $\ge0$. We define a random sequence $S_0\subset S_1\subset\dots$ of subsets of $X$.

\emph{Start.} We take a random matching $\pi$ with the law $\Prob_X$. Independently, every pair $(x,y)$ of $\pi$ is a \emph{seed} with the probability $\sP(x,y)$, and every mark $x$ of $\pi$ with the probability $\sm(x)$. $S_0$ is the set of the defects in all seeds. Since $1=s+(1-s)$ in every factor of the weight,
\begin{equation}\label{eq:fresh0}
 \text{given $S_0$ and what happens in $S_0$, the rest $\pi|_{X\setminus S_0}$ has the law $\Prob_{X\setminus S_0,1}$.}
\end{equation}

\emph{One step.} A \emph{rule} $(S;V,\theta_1,\theta_2)$ consists of sets $V\subset S\subset X$, such that $X\setminus S$ and $X\setminus V$ have a charge $\ge0$, and of two types. We take independent random matchings $\rho$ of $X\setminus S$ and $\tau$ of $X\setminus V$ with the laws $\Prob_{X\setminus S,\theta_1}$ and $\Prob_{X\setminus V,\theta_2}$, and
\[
 S^+=S\cup\text{ all components of $\cG(\rho,\tau)$ that contain a defect of }S\setminus V .
\]
(The vertices of this graph are the defects in $X\setminus V$. Those in $S\setminus V$ have no partner in $\rho$.) No pair of $\rho$ or $\tau$ connects $S^+$ with $X\setminus S^+$. So
\begin{equation}\label{eq:fresh}
 \begin{aligned}
 &\text{given $S^+$ and the pairs in $S^+$, the rests of $\rho$ and $\tau$ on $X\setminus S^+$}\\
 &\text{are independent and have the laws }\Prob_{X\setminus S^+,\theta_1},\ \Prob_{X\setminus S^+,\theta_2} .
 \end{aligned}
\end{equation}

\emph{The sequence.} The first step from $S_0$ to $S_1$ has the rule $(S_0;\emptyset,1,0)$. If the step from $S=S_{j-1}$ to $S^+=S_j$ had the rule $(S;V,\theta_1,\theta_2)$, then the next step has one of the rules
\begin{equation}\label{eq:rules}
 {\rm(i)}\ (S^+;V,\theta_2,\theta_2),\qquad{\rm(ii)}\ (S^+;S,\theta_1,\theta_1),
\end{equation}
each with the probability $\frac12$. \emph{In the first step we take for $\rho$ the rest $\pi|_{X\setminus S_0}$ of the matching of the start, which has the right law by \eqref{eq:fresh0}, and a new matching $\tau$. In all later steps new independent matchings are used.}

\emph{The end.} Let $q=\frac12$ and let $K$ be independent of everything with $\Prob(K=j)=(1-q)q^j$, $j\ge0$. We stop at $S_K$. Let
\[
 \sM(X)=\E\,\abs{D(S_K)}=(1-q)\sum_{j\ge0}q^j\,\E\,\abs{D(S_j)} .
\]
If $X$ has the charge zero and $\sP=0$, then $S_K$ is empty. For the marks this set contains more and more of the surroundings of the seeds, in which the matchings are not unique.

\begin{lemma}[The holes in $S_j$]\label{lem:holes}
$\abs{H(S_j)}\le\abs{H(S_0)}+2\sum_{i=1}^j\abs{D(S_i)}$, and so $\sum_jq^j\abs{S_j}\le C\abs{S_0}+C\sum_jq^j\abs{D(S_j)}$.
\end{lemma}
\begin{proof}
$A=S^+\setminus S$ is a union of pairs of $\rho$ and of marks of $\rho$. A mark $x$ of $\rho$ in $A$ is not a component of $\cG(\rho,\tau)$, so it has a partner in $\tau$, which is a doublon in $S^+$. So there are at most $\abs{D(S^+)}$ such marks, and $\abs{H(A)}\le\abs{D(A)}+\abs{D(S^+)}$. This is the first claim. In the sum over $j$ we exchange the sums over $i$ and $j$.
\end{proof}

\subsection{How the law of a step depends on a place}
Let $X'$ be obtained from $X$ by a move or by an addition of a set $B$. For a move we identify the subsets of $X$ and $X'$. For an addition a subset of $X$ is a subset of $X'$ that does not meet $B$. We compare the step with the rule $(S;V,\theta_1,\theta_2)$, $S\subset X$, for $X$ and for $X'$. Let $\mathsf p(T)$ and $\mathsf p'(T)$ be the probabilities of $S^+=T$, and
\[
 1-\mathsf A=1-\sum_{T\subset X}\sqrt{\mathsf p\,\mathsf p'}=\frac12\sum_{T\subset X}\big(\sqrt{\mathsf p}-\sqrt{\mathsf p'}\big)^2+\frac12\Prob'(S^+\cap B\ne\emptyset)
\]
(with $B=\emptyset$ for a move). Let $S^{++}$ be the set after the next step, with one of the rules \eqref{eq:rules}. We say that a defect $y$ is \emph{active} in these two steps, if $y\in S^{++}$, and if $y$ has a partner that belongs to $S^{++}$ in at least one of the four matchings of these two steps. \emph{So at most $5\abs{D(S^{++})}$ defects are active}, namely doublons in $S^{++}$ and their partners.
\begin{lemma}[One step]\label{lem:step}
(a) For a move of $y$ we have $1-\mathsf A\le C\,\Prob_X(y\text{ is active in the two steps}\mid S)$.

(b) For an addition of $B$ we have $1-\mathsf A\le C\,\Prob_{X\cup B}(S^{++}\cap B\ne\emptyset\mid S)$.

For the start let $\mathsf p(T)=\Prob_X(S_0=T)$, and call $y$ active if $y\in S_1$ and $y$ has a partner that belongs to $S_1$ in $\pi$ or in the matching $\tau$ of the first step. Then:

(c) For a move of $y$ we have $1-\mathsf A\le C\,\Prob_X(y\text{ is active})+C\varkappa^2\sm(y)\,p_X(y)$, and the last term is absent if $y$ is a doublon.

(d) For an addition of $B$ we have $1-\mathsf A\le C\,\Prob_{X\cup B}(S_1\cap B\ne\emptyset)$.

In (a) and (c) one may take $\Prob_{X'}$ in place of $\Prob_X$.
\end{lemma}
\begin{proof}
(a) If $\rho,\tau$ are matchings for $X$, we get matchings for $X'$ with the same pairs, and the weight changes by a factor $t(\rho)t(\tau)$, where $t(\rho)\in[c,C]$ depends only on the partner of $y$ in $\rho$, and $t(\rho)=1$ if $y$ has no partner in $\rho$ or if $y\notin X\setminus S$, and the same for $\tau$. (For the type $1$ and a mark $y$ there is the factor $z_1(y')/z_1(y)$. We treat it in the same way, see the end of this part.) So $\mathsf p'(T)=\mathsf p(T)\,r(T)$, $r(T)=\E[t(\rho)t(\tau)\mid S^+=T]/\E[t(\rho)t(\tau)]\in[c,C]$, and
\[
 1-\mathsf A=\tfrac12\,\E\big(1-\sqrt{r(S^+)}\big)^2\le C\,\E\big(r(S^+)-1\big)^2\le C\sup_\phi\,\Cov\big(t(\rho)t(\tau),\phi(S^+)\big)^2 ,
\]
where the supremum is over the functions $\phi$ of $S^+$ with $\E\,\phi^2=1$. Let $(\tilde\rho,\tilde\tau)$ be an independent copy of $(\rho,\tau)$. The covariance is
\[
 \E\big[(t(\rho)-t(\tilde\rho))\,t(\tau)\,\phi(S^+)\big]+\E\big[t(\tilde\rho)\,(t(\tau)-t(\tilde\tau))\,\phi(S^+)\big] ,\qquad S^+=S^+(\rho,\tau) .
\]
Consider the second term, and the component $\cU$ of $y$ in $\cG(\tau,\tilde\tau)$. If $\cU\cap S^+=\emptyset$, and if we exchange $\tau$ and $\tilde\tau$ on $\cU$, then $S^+$ does not change, because no pair of $\rho$ or $\tau$ leaves $S^+$, and the pairs inside do not change. The bracket changes its sign. By \eqref{eq:exchange} these events contribute zero. So the second term is at most $C\,\E[\abs\phi;\mathcal A]\le C\,\Prob(\mathcal A)^{1/2}$, where $\mathcal A$ is the event that $t(\tau)\ne t(\tilde\tau)$ and $\cU\cap S^+\ne\emptyset$. Given $S^+$ and the pairs inside, the rest of $\tau$ has the law $\Prob_{X\setminus S^+,\theta_2}$ by \eqref{eq:fresh}, and $\tilde\tau$ has the law $\Prob_{X\setminus V,\theta_2}$ and is independent of them. \emph{These are exactly the laws of the two matchings of the next step with the rule} (i). So for the probability of an event that concerns only $S^+$, the pairs inside of $S^+$ and the next step, we may take them for these matchings, although in the definition the next step uses new ones. On a path in $\cG(\tau,\tilde\tau)$ from $y$ to $S^+$ all pairs before the first point of $S^+$ belong to $\tilde\tau$ or to the rest of $\tau$. So on $\mathcal A$ $y$ belongs to $S^{++}$. Since $t(\tau)\ne t(\tilde\tau)$, $y$ has a partner in $\tau$ or in $\tilde\tau$. It belongs to $S^{++}$ too, because the pairs of $\tau$ inside of $S^+$ stay there, and the other pairs of $\tau$ and all pairs of $\tilde\tau$ are pairs of the next step. So $y$ is active. In the first term we consider $\cG(\rho,\tilde\rho)$ on $X\setminus S$ in the same way. Here $\tilde\rho$ has the law $\Prob_{X\setminus S,\theta_1}$ and the rest of $\rho$ the law $\Prob_{X\setminus S^+,\theta_1}$. These are the laws in the rule (ii), and we use them in the same way. Each rule has the probability $\frac12$. This proves (a). If $\theta_1$ or $\theta_2$ is $1$ and $y$ is a hole, let $t=z_1(y')/z_1(y)$ for the matchings in which $y$ is a mark. If $y$ is a mark in $\tau$ and in $\tilde\tau$, then again $t(\tau)=t(\tilde\tau)$. So nothing else changes. By the symmetry between $X$ and $X'$ and by Lemma~\ref{lem:local}(a), or directly by exchanging their roles, we may take $\Prob_{X'}$.

(b) Let $\rho',\tau'$ be the matchings for $X'=X\cup B$, and $\mathcal B$ the event that both contain $\beta$. By Lemma~\ref{lem:local}(c) $\Prob'(\mathcal B)\ge c$, and given $\mathcal B$ the rests are the matchings for $X$. Then $S^+$ does not meet $B$, and is the same as without $B$. So $\mathsf p(T)=\Prob'(S^+=T\mid\mathcal B)$ for $T\subset X$. On the other hand, for $T\subset X$ the sum of the weights with $S^+=T$ is the sum over the pairs inside of $T$ times $Z_{\theta_1}(X'\setminus T)Z_{\theta_2}(X'\setminus T)$. So Lemma~\ref{lem:local}(c) gives $c\,\mathsf p(T)\le\mathsf p'(T)\le C\mathsf p(T)$, and
\[
 \sum_{T\subset X}\big(\sqrt{\mathsf p}-\sqrt{\mathsf p'}\big)^2\le C\sum_{T\subset X}\frac{(\mathsf p-\mathsf p')^2}{\mathsf p'}\le C\sup_\phi\big(\E'[\phi(S^+)\mid\mathcal B]-\E'\phi(S^+)\big)^2 ,
\]
with the supremum over the functions $\phi$ that vanish on the sets that meet $B$, $\E'\phi^2=1$. The bracket is $\Cov'(\one_{\mathcal B},\phi(S^+))/\Prob'(\mathcal B)$. We write $\one_{\mathcal B}=t(\rho')t(\tau')$, where now $t$ is $1$ if the matching contains $\beta$, and $0$ otherwise, and continue as in (a), with the union $\cU$ of the components that meet $B$. If $\cU\cap S^+=\emptyset$, the exchange on $\cU$ changes the sign. So the covariance is at most $C\,\Prob'(S^{++}\cap B\ne\emptyset)^{1/2}$. Finally $S^+\subset S^{++}$.

(c) Now the random object is $\pi$ together with the choice of the seeds. Let $(\tilde\pi,\tilde S_0)$ be an independent copy. In \eqref{eq:exchange} we exchange also the choice of the seeds. The change of the weight is a factor $t$ that depends only on the partner of $y$ and on the choice for this pair, or for the mark $y$. By (S1), (S2) $t\in[c,C]$, and for a mark
\[
 \abs{t-1}\le C\varkappa\ \text{ if $y$ is a seed},\qquad\abs{t-1}\le C\varkappa\,\sm(y)\ \text{ if not}.
\]
As in (a) we have to estimate $\E[(t-\tilde t)\,\phi(S_0)]$ for $\E\,\phi^2=1$. Let $\cU$ be the component of $y$ in $\cG(\pi,\tilde\pi)$. If $\cU$ contains no seed, neither of $\pi$ nor of $\tilde\pi$, the exchange on $\cU$ does not change $S_0$, and these events contribute zero. If $\cU=\{y\}$, then $y$ is a mark in both, and at least one of them is a seed. These events contribute at most $C\varkappa\,\E[\abs\phi;y\text{ is a seed}]+C\varkappa\,\sm(y)\,\E[\abs\phi;y\text{ is a mark of }\pi]\le C\varkappa(\sm(y)p_X(y))^{1/2}$. In the other cases we get at most $C\,\Prob(\cU\cap S_0\ne\emptyset,\cU\ne\{y\})^{1/2}$ and the same with $\tilde S_0$, which has the same probability. Now $\pi|_{X\setminus S_0}$ is the matching $\rho$ of the first step, and we may take $\tilde\pi$ for $\tau$, because it has the law $\Prob_X$ and is independent of $\pi$ and $S_0$. A pair of $\pi$ with a defect in $S_0$ lies in $S_0$. So on a path in $\cU$ from $y$ to $S_0$ all pairs before the first point of $S_0$ belong to $\rho$ or to $\tau$, and $y\in S_1$. Since $\cU\ne\{y\}$, $y$ has a partner in $\pi$ or in $\tau$, and this partner belongs to $S_1$ too. So $y$ is active.

(d) We combine the proofs of (b) and (c). $\mathcal B$ is the event that $\pi'$ contains $\beta$ and that no pair of $\beta$ is a seed, and $\Prob'(\mathcal B)\ge c$.
\end{proof}

\begin{lemma}[Insertion]\label{lem:insert}
Let $S\subset X$ and a rule $(S;V,\theta_1,\theta_2)$ be given. In the sums $B$ runs over all sets as in the definition of an addition.
\begin{align*}
 \sum_B\Prob_{X\cup B}(S^+\cap B\ne\emptyset\mid S)&\le C\,\E_X\big[\abs{S^+}\,\big|\,S\big],\\
 \sum_B\Prob_{X\cup B}(S_0\cap B\ne\emptyset)&\le C\sum_x\bs(x)+C\,\E_X\abs{D(S_0)}+C\sum_x\big(\sm(x)+\bs(x)\big)p_X(x) .
\end{align*}
\end{lemma}
\begin{proof}
Let $\rho',\tau'$ be matchings for $X\cup B$, $\rho,\tau$ their images under the map of Lemma~\ref{lem:local}(b). If $S^+(\rho',\tau')$ meets $B$, there is a path in $\cG(\rho',\tau')$ from $S\setminus V$ to $B$. Let $u$ be its last point before the first point of $B$. The pairs of this path up to $u$ belong to $\rho$ and $\tau$, so $u\in S^+(\rho,\tau)$. In $\rho'$ or in $\tau'$ $u$ has a partner in $B$. We fix $\rho,\tau$ and $u$ and sum over $B$, $\rho'$, $\tau'$. By \eqref{eq:fiberu} for one of the two matchings and \eqref{eq:fiber} for the other one this is at most $CW_{\theta_1}(\rho)W_{\theta_2}(\tau)$, because for a given $h_1$ there are at most $C$ sets $B$, and the sums of $w(h_1,y)$ and $w(x,h_1)$ over $h_1$ are bounded. The sum over $u$ gives $\abs{S^+(\rho,\tau)}$. Finally the partition functions of the sets for $X\cup B$ are at least $c$ times those for $X$.

For $S_0$ let $\pi$ be the image of $\pi'$. If $S_0\cap B\ne\emptyset$, there is a seed of $\pi'$ with a defect in $B$. If it is a pair in $B$, we get at most $C\bs(h_1)$ by (S2). Let it be a pair or a mark on a path $y,h_i,\dots,\bar h_l,x$ as in the proof of Lemma~\ref{lem:local}(b). By (S2), (S3) the probability of a seed on this path is at most
\[
 \sP(h_i,y)+\sP(x,\bar h_l)+C\bs(h_1)\le C\min(1+\abs{h_1-y},1+\abs{x-h_1})^{\mathfrak a_1}\,\sP(x,y) .
\]
In fact, if $h_1$ is nearer to $y$ than to $x$, then the three terms are at most $C(1+\abs{h_1-y})^{\mathfrak a_1}$ times $\bs(y)$, $\sP(x,y)$ and $\bs(y)$, and in the other case we use $x$ in the same way. Together with \eqref{eq:twoprod} the sum over $h_1$ is at most $C\,\sP(x,y)\sum_z\max(w(z,y),w(x,z))\min(1+\abs{z-y},1+\abs{x-z})^{\mathfrak a_1}\le C\sP(x,y)$. The sum over the pairs of $\pi$ has the mean $C\,\E_X\abs{D(S_0)}$. If the path begins with a mark $h_i$, then $x$ is a mark of $\pi$, and we get in the same way at most $C\sum_zw(x,z)(1+\abs{x-z})^{\mathfrak a_1}(\bs(x)+\sm(x))\le C(\bs(x)+\sm(x))$.
\end{proof}

\section{An operator inequality}\label{sec:clean}
\subsection{Statement}
We consider the Hamiltonians of the class of Section~\ref{sec:class}. Let $0\le\mu\le C$ and $\sG=\sH+(2d-\mu R^{-2})q_\Lambda$, $E_\sG$ the lowest eigenvalue of $\sG$ on the whole Fock space. For a state $f$ let $f(X)$ be the component with the configuration $X$ of the holes and the doublons.
\begin{proposition}[Cleaning around the real holes]\label{prop:clean}
Let $\sm$ and $\sP$ satisfy {\rm(S1)} to {\rm(S3)}. There are constants $C$, $U_0$, which depend only on $d$, $s_0$, $C_0$ and on the constants in these assumptions, such that for $U\ge U_0$, $\varepsilon\le1$ and for every state $f$ with a charge $h\ge0$
\begin{multline*}
 \ip f{(\sG-E_\sG)f}\ge\frac U2\sum_X\norm{f(X)}^2\,\sM(X)-C\varepsilon J\sum_x\bs(x)\,\norm f^2\\
 -C\sum_X\norm{f(X)}^2\sum_x\big[(\varkappa^2+\varepsilon J)\,\sm(x)+\varepsilon J\,\bs(x)\big]\,p_X(x) .
\end{multline*}
\end{proposition}
\emph{There is no error that is proportional to the volume, except where we have put seeds for the pairs.} If $\sP=0$ and $\bs=0$, the error is proportional to the number of the real holes near the seeds.

\subsection{Proof}
\emph{Step 1, removal of a random set of doublons.} For a configuration $X$ of the charge $h$ and a set $\mathsf R$ of sites let $\mathsf p_X(\mathsf R)=\Prob(D(S_K)=\mathsf R)$ for the sequence of Section~\ref{sec:chain}. Let $F_{\mathsf R}$ be the operator that maps the component $f(X)$ to
\[
 \sqrt{\mathsf p_X(\mathsf R)}\ \prod_{x\in\mathsf R}c_{x\downarrow}\sD_x\,f(X),
\]
with the product in a fixed order. It replaces the doublons in $\mathsf R$ by electrons with spin up. On the sector with the charge $h$ we have $\sum_{\mathsf R}F_{\mathsf R}^*F_{\mathsf R}=1$. The states $F_{\mathsf R}f$ lie in other sectors, and $\sG\ge E_\sG$ on all of them. So
\begin{equation}\label{eq:start}
 0\le\sum_{\mathsf R}\ip{F_{\mathsf R}f}{(\sG-E_\sG)F_{\mathsf R}f}=\ip f{(\sG-E_\sG)f}+\re\sum_{\mathsf R}\Big[\ip{F_{\mathsf R}f}{\sG F_{\mathsf R}f}-\ip{F_{\mathsf R}^*F_{\mathsf R}f}{\sG f}\Big] .
\end{equation}
\emph{The excess of the energy of $f$ appears here only once, and $f$ is arbitrary.} We calculate the sum on the right side for each term of $\sG$. The diagonal terms $UD_\Lambda+(2d-\mu R^{-2})q_\Lambda$ give
\[
 -(U-2d+\mu R^{-2})\sum_X\norm{f(X)}^2\,\E\,\abs{D(S_K)}=-(U-2d+\mu R^{-2})\sum_X\norm{f(X)}^2\,\sM(X) .
\]

\emph{Step 2, one local operator.} Let $W$ be one of the operators $V_{0,xy}$, $-JP_{xy}$, $Z'_S$, $Z''_S$, which acts on a connected set $Q$ of at most $s_0$ sites, and let $W_{X'X}$ be its matrix elements between the configurations. They are operators for the spins, of the norm at most $\norm W$, and zero unless $X$ and $X'$ are equal outside of $Q$. $W$ conserves the charge.

If $\mathsf R\cap Q=\emptyset$, then $W$ commutes with the product in $F_{\mathsf R}$, and the contribution of $\mathsf R$ is
\[
 -\frac12\re\sum_{X,X'}\big(\sqrt{\mathsf p_X(\mathsf R)}-\sqrt{\mathsf p_{X'}(\mathsf R)}\big)^2\ip{f(X')}{W_{X'X}f(X)} .
\]
If $\mathsf R\cap Q\ne\emptyset$, we estimate both terms separately. Both are at most
\[
 C\norm W\sum_{X,X'}\big(\mathsf p_X(\mathsf R)+\mathsf p_{X'}(\mathsf R)\big)\norm{f(X)}\norm{f(X')},
\]
where the sum runs over the pairs that are equal outside of $Q$ and have the same charge. For $V_{0,xy}$, $P_{xy}$ and $Z'_S$, which conserve the number of the doublons in $Q$, only pairs with the same number of doublons occur. (In the first term $W$ acts after the removal. The configurations $X\setminus\mathsf R$, $X'\setminus\mathsf R$ have the same number of doublons, and $\mathsf R$ is the same.)

Now let $X\ne X'$ be such a pair, and let $X'$ have $n\ge0$ doublons more than $X$. Then there is a sequence of at most $C$ moves from $X$ to a configuration $X_1$, and $X'=X_1\cup B$ is an addition of $n$ pairs, or $X'=X_1$ if $n=0$. All this happens in $Q$. We move the holes of $X$ that are not in $X'$ to places of holes of $X'$ that are not in $X$, and the doublons in the same way. So two defects of the same kind never meet. (Here we use that $H$ and $D$ do not have to be disjoint in Section~\ref{sec:match}.) We write $\iota X\subset X'$ for the image of $X$, and identify the subsets of $X$ with subsets of $X'$. Let $\omega$ be the whole history of the random sequence: $K$, the rules, and the sets $S_0,\dots,S_K$. Let $\mathsf p_X(\omega)$ be its probability for $X$, and $\mathsf p_{X'}(\omega)$ the probability of the same history for $X'$. Histories for $X'$ with sets that meet $B$ do not occur for $X$. Let
\[
 T(X,X')=2-2\sum_\omega\sqrt{\mathsf p_X\mathsf p_{X'}}=\sum_\omega\big(\sqrt{\mathsf p_X}-\sqrt{\mathsf p_{X'}}\big)^2+\Prob_{X'}(S_K\cap B\ne\emptyset) .
\]
We have $(\sqrt{\sum a_i}-\sqrt{\sum a_i'})^2\le\sum(\sqrt{a_i}-\sqrt{a_i'})^2$ and $\mathsf p+\mathsf p'=(\sqrt{\mathsf p}-\sqrt{\mathsf p'})^2+2\sqrt{\mathsf p\mathsf p'}$. If $D(S_K)\cap Q=\emptyset$ for a history without $B$, then the set $\mathsf R$ is the same for $X$ and $X'$. So the two contributions are together at most
\begin{equation}\label{eq:oneW}
 C\norm W\sum_{X,X'}\norm{f(X)}\norm{f(X')}\Big[T(X,X')+\sum_{\omega:\,D(S_K)\cap Q\ne\emptyset}\sqrt{\mathsf p_X(\omega)\mathsf p_{X'}(\omega)}\Big] .
\end{equation}
The terms with $X=X'$ give at most $C\norm W\sum_X\norm{f(X)}^2\Prob_X(D(S_K)\cap Q\ne\emptyset)$. The second term in \eqref{eq:oneW} is at most the same, by $2\sqrt{\mathsf p\mathsf p'}\norm f\norm{f'}\le\mathsf p\norm f^2+\mathsf p'\norm{f'}^2$. The sum over all $W$ of these terms is at most $C\sum_X\norm{f(X)}^2\sM(X)$, because the norms of the operators at one site add up to at most $C$.

\emph{Step 3, the loss is additive.} The probability of a history is $(1-q)q^K$ times the product of the probabilities of the steps. Let $\omega_j=(S_0,\dots,S_{j-1})$ together with the rules up to the one of the step from $S_{j-1}$ to $S_j$, let $\Pi_X(\omega_j)$ be the product of the probabilities of these steps and rules, without the factors for $K$, and $1-\mathsf A_j(\omega_j)$ the number of Lemma~\ref{lem:step} for the next set $S_j$. ($\omega_0$ is empty, and $S_0$ is the start.) From $1-\prod_{i\le K}A_i=\sum_{j\le K}\prod_{i<j}A_i(1-A_j)$ in the form of a sum over the histories, and $\sum_{K\ge j}(1-q)q^K=q^j$, we get the \emph{identity}
\begin{equation}\label{eq:additive}
 T(X,X')=2\sum_{j\ge0}q^j\sum_{\omega_j}\sqrt{\Pi_X(\omega_j)\,\Pi_{X'}(\omega_j)}\ \big(1-\mathsf A_j(\omega_j)\big) .
\end{equation}
\emph{Here the weights of $X$ and $X'$ are not compared for a whole history. This would give a constant to the power $j$.} We only use
\begin{equation}\label{eq:am}
 2\sqrt{\Pi_X\Pi_{X'}}\,\norm{f(X)}\norm{f(X')}\le\Pi_X\norm{f(X)}^2+\Pi_{X'}\norm{f(X')}^2 .
\end{equation}

\emph{Step 4, moves.} Let $n=0$. The numbers $(1-\mathsf A_j)^{1/2}$ are, up to the factor $\sqrt2$, distances of unit vectors. So for a sequence of moves $1-\mathsf A_j(\omega_j)$ is at most $C$ times the sum over the moves. By Lemma~\ref{lem:step}(a), (c) and Lemma~\ref{lem:local}(a), applied to the matchings of two steps, it is at most
\[
 C\sum_{y\in Q}\Prob_X\big(y\text{ is active in the steps }j,j+1\mid\omega_j\big)+C\varkappa^2\one_{j=0}\sum_{y\in Q}\sm(y)p_X(y),
\]
and the same with $X'$, where for $j=0$ the step $1$ is meant. We use this in \eqref{eq:am} for $X$ in the first term, and for $X'$ in the second one. Now we sum over $W$ and over $X'$. In the steps $j$ and $j+1$ at most $5\abs{D(S_{j+1})}$ defects are active. Since $\sum_jq^j\,\E_X\abs{D(S_{j+1})}\le\sM(X)/(q(1-q))$, all moves together cost at most
\[
 C\sum_X\norm{f(X)}^2\Big[\sM(X)+\varkappa^2\sum_y\sm(y)p_X(y)\Big] .
\]
\emph{The loss at the step $j$ has the form of the gain at the step $j+1$, and the step $j+1$ is made with the probability $q$, if the step $j$ is made.}

\emph{Step 5, additions.} Let $n\ge1$. This happens only for $W=Z''_S$, $S=Q$. We have $1-\mathsf A_j(X,X')\le2(1-\mathsf A_j(X,X_1))+2(1-\mathsf A_j(X_1,X'))$. The first term belongs to moves. It is estimated as in Step 4. For the bound with $X'$ we use Lemma~\ref{lem:local}(c) for the matchings of the two steps, one after the other: for given sets, which do not meet $B$, each of these at most four matchings for $X'$ contains $\beta$ with a probability of at least $c$, and then its rest has the law of the matching for $X_1$. (At the start we demand also that no pair of $\beta$ is a seed.) So the probability that $y$ is active in the two steps is for $X_1$ at most $C$ times the one for $X'$. \emph{Only two steps are compared, and not the history before them.} The second term is by Lemma~\ref{lem:step}(b), (d) at most $C\,\Prob_{X'}(S_{j+1}\cap B\ne\emptyset\mid\omega_j)$.

\emph{The part with $X'$ in \eqref{eq:am}.} For a given $X'$ the sum over $Q$ and $B\subset X'\cap Q$ of $\norm{Z''_Q}\Prob_{X'}(S_{j+1}\cap B\ne\emptyset\mid\omega_j)$ is at most $C\varepsilon J\,\E_{X'}[\abs{S_{j+1}}\mid\omega_j]$.

\emph{The part with $X$.} The moves from $X$ to $X_1$ do not touch the defects that belong to $X$ and to $X'$, and no defect of $B$ belongs to $X$. So $B$ is disjoint from $X$ too, and the same moves lead from $X\cup B$ to $X_1\cup B=X'$. By Lemma~\ref{lem:local}(a), used for the matchings of the steps $j$ and $j+1$ only, we may replace $\Prob_{X'}$ by $C\,\Prob_{X\cup B}$. For given $X$ and $B$ there are at most $C$ configurations $X'$. For a given $X$ the sum over all $X'$ of $\norm{Z''_Q}\Prob_{X'}(S_{j+1}\cap B\ne\emptyset\mid\omega_j)$ is therefore by Lemma~\ref{lem:insert} at most $C\varepsilon J\,\E_X[\abs{S_{j+1}}\mid\omega_j]$ for $j\ge1$. In fact, either $S_j$ meets $B$, and this is the first estimate of the lemma for the step $j$. Or $S_j$ does not meet $B$. The probability of such a set for $X'$ is at most $C$ times the one for $X$, as in the proof of Lemma~\ref{lem:step}(b), and we use the lemma for the step $j+1$. For $j=0$ we use the second estimate of the lemma for $S_0$ and the first one for $S_1$. We have $\E_X\abs{S_0}\le2\,\E_X\abs{D(S_0)}+\sum\sm(x)p_X(x)$. By Lemma~\ref{lem:holes} all additions together cost at most
\[
 C\varepsilon J\sum_X\norm{f(X)}^2\Big[\sM(X)+\sum_x\big(\sm(x)+\bs(x)\big)p_X(x)+\sum_x\bs(x)\Big] .
\]

\emph{Step 6, the end.} We insert all this into \eqref{eq:start} and get
\[
 \ip f{(\sG-E_\sG)f}\ge(U-C)\sum_X\norm{f(X)}^2\sM(X)-\dots,
\]
where the dots are the errors in the proposition. For $U\ge2C$ this is the claim. The sums over the configurations are finite, because $\Lambda$ is finite. The sums over the histories converge absolutely, because the numbers of the defects are bounded and $\sum_jq^j$ converges. \qed

\subsection{What the inequality controls}
\begin{corollary}\label{cor:gain}
Let $\pi,\tilde\pi$ be independent with the law $\Prob_X$. The open paths of $\cG(\pi,\tilde\pi)$ are the components with one hole more than doublons. Every such path $\gamma$ has a mark $m(\gamma)$ of $\pi$ and a mark $\tilde m(\gamma)$ of $\tilde\pi$ as its ends, and it is a single point if and only if these are equal. The number of the open paths is the charge. We have
\begin{equation}\label{eq:gain}
 \sM(X)\ge c\,\E_X\sum_{(x,y)\in\pi}\sP(x,y)+c\,\E_X\sum_\gamma\sm(m(\gamma))\,\abs{D(\gamma)} .
\end{equation}
Moreover, if $p_X(x)\le\frac12$, then $p_X(x)\le2\,\Prob\big(x=m(\gamma)\text{ for an open path with }D(\gamma)\ne\emptyset\big)$.
\end{corollary}
\begin{proof}
$\sM(X)\ge(1-q)\E\abs{D(S_0)}+(1-q)q\,\E\abs{D(S_1)}$. The first term contains the seeds among the pairs. If the mark $m(\gamma)$ is a seed, then $\gamma\subset S_1$, because in the first step $\rho$ is the rest $\pi|_{X\setminus S_0}$, and $\tilde\pi$ can be taken for $\tau$. The last claim holds, because $x$ is a mark of $\pi$ and not of $\tilde\pi$ with the probability $p_X(x)(1-p_X(x))$.
\end{proof}
\begin{lemma}[Change of a smooth count]\label{lem:count}
Let $0\le g\le1$ be a function on $\Lambda$ and $n_g(X)=\sum_{x}g(x)p_X(x)$, which is the mean of the sum of $g$ over the marks.

(a) If $X'$ is obtained from $X$ by moving $y$ to $y'$, then
\[
 \big(n_g(X')-n_g(X)\big)^2\le C\big(g(y')-g(y)\big)^2p_X(y)^2+C\,\E_X\Big[\sum_{\gamma\ni y}\big(g(m(\gamma))-g(\tilde m(\gamma))\big)^2\Big],
\]
where the first term is absent if $y$ is a doublon.

(b) If $X'=X\cup B$, then $\big(n_g(X')-n_g(X)\big)^2\le C\,\E_{X'}\Big[\sum_{\gamma\cap B\ne\emptyset}\big(g(m(\gamma))-g(\tilde m(\gamma))\big)^2\Big]$.
\end{lemma}
\begin{proof}
(a) Let $N(\pi)$ be the sum of $g$ over the marks of $\pi$, for $X$. Let $t\in[c,C]$ be the factor by which the weight changes, as in the proof of Lemma~\ref{lem:step}(a), for one matching of the type $0$. If $y$ is a mark, then $t=1$. So
\[
 n_g(X')-n_g(X)=\big(g(y')-g(y)\big)\frac{p_X(y)}{\E\,t}+\frac{\Cov(N,t)}{\E\,t} .
\]
The covariance is $\frac12\E[(N(\pi)-N(\tilde\pi))(t(\pi)-t(\tilde\pi))]$. $N(\pi)-N(\tilde\pi)$ is the sum of $g(m(\gamma))-g(\tilde m(\gamma))$ over the open paths. If $\gamma$ does not contain $y$, the exchange on $\gamma$ changes the sign of this term, and $t(\pi)-t(\tilde\pi)$ does not change. So only the path through $y$ remains, and the claim follows from the Cauchy--Schwarz inequality.

(b) $n_g(X)$ is the mean of $N(\pi')$ for $X'$, given that $\pi'$ contains $\beta$. So the difference is $-\Cov'(N,\one_{\pi'\supset\beta})/\Prob'(\pi'\supset\beta)$, and we argue in the same way.
\end{proof}

\section{Labels of the real holes}\label{sec:labels}
\subsection{Setting}
\emph{From now on $\sH=YHY^*$ is the transformed Hubbard Hamiltonian of Lemma~\ref{lem:circuit}.} So $\varepsilon=C/U$, and a condition that $\varepsilon$ is small is a condition on $R$. For every charge $\sH$ has the same lowest energy as the Hubbard Hamiltonian, so \cite[Theorem 1.1]{V} holds for the function $E$ below. (In \cite{V} the interaction is $\frac U2\sum_x(n_x-1)^2$, and $X_h$ there is the number $E_h-E_0+2dh$ here.) Lengths are measured in units of $R$ and energies in units of $R^{-2}$, as in \cite[Section 3]{M}. (In the functions $\sP$ and $w$ we keep the lattice distance.) For a set $Y$ of sites $\abs Y$ is $R^{-d}$ times the number of its sites, and $V=\abs\Lambda$. We use the energies $\cE_Y^\mu$ of \cite[(3.2)]{M} and the function $E(\rho)$ of \cite[Section 3.3]{M}, the lowest energy per volume for the charge $\rho$ per volume. In the original units $E(\rho)=R^{d+2}e_U(\rho R^{-d})$. Let
\[
 m_0=\lim_{\rho\downarrow0}\frac{E(\rho)}\rho ,\qquad 0<\nu<1,\quad b=\frac\nu8,\quad\rho_0=(1-\nu)\rho_*,
\]
let $m$ be the slope of a supporting line of $E$ at $\rho_0$, and $p=m\rho_0-E(\rho_0)\ge0$. $E$ is convex and $E(0)=0$. So $m_0\le m$, and
\begin{equation}\label{eq:p}
 E(\rho)\ge m_0\,\rho\quad\text{for all }\rho\in[-R^d,R^d],\qquad 0\le p\le(m-m_0)\,\rho_0 .
\end{equation}
(The right derivative of a convex function is the slope of a supporting line.) By \cite[Theorem 1.1]{V} $(\kappa_d-\zeta)\rho\le E(\rho)\le(\kappa_d+\zeta)\rho+\zeta$ on $[0,\rho_*]$ for every $\zeta>0$ and large $U$. So $m_0$ and $m$ are as close to $\kappa_d$ as we like for large $R$. \emph{The aim is $m=m_0$.} We write $\cE_Y$ for $\cE_Y^{m_0}$. States are normalized, if nothing else is said, and for other vectors the energies are the values of the quadratic forms. For every state $f$
\begin{equation}\label{eq:zero}
 \cE_\Lambda(f)=R^2\ip f{(\sG-E_\sG)f}-o(1)V\qquad(\mu=m_0,\ L\to\infty),
\end{equation}
where the $o(1)$ depends on $L$ only. All states have a fixed charge $h\ge0$.

\subsection{Labels}
We use the cubes $Q$ of side $s_1=\ell_1$, the blocks $B$ of the sides $\ell_1<\dots<\ell_k$ and the functions $\chi_B$ of \cite[Section 3.1]{J}, and the numbers $\ell_j$, $K_j$, $b_j$, $b_j'$, $\gamma_j$, $\varepsilon_j$ of \cite[Sections 4, 5]{M}: $b_0=\frac12b$, $b_j=(2-2^{1-j})b$ and $\gamma_j=2^{-j-2}b$ for $j\ge1$, $b_j'$ is the mean of $b_{j-1}$ and $b_j$, and
\[
 K_j^2=c_5\,2^{-j}\gamma_j\,\ell_j^{2d-1}s_1^2,\qquad\varepsilon_j=\tfrac\pi2e^{-K_j\gamma_j/12},\qquad\ell_j^{10}\le\ell_{j+1}\le\ell_j^{100} .
\]
$L$ is a multiple of $4$ and $L/R$ a multiple of $\ell_k$. By the choice of $s_1$ in \cite[Section 3.1]{J} $R\ell_k$ is an integer, so this is no restriction for the limits $L\to\infty$. \emph{Distances.} The distance of two sets is the usual one, in units of $R$. This is meant in (R3), in \eqref{eq:deep}, for the functions $\tilde s$ and for the numbers $D$ below. Only if we say that the distance is a number of \emph{cubes}, it is the number of the steps from a cube to a neighbor that lead from one cube to the other. In place of the net charge we count the real holes,
\[
 n_B(X)=\sum_x\chi_B(x)^2\,p_X(x),\qquad u_B=\frac{n_B}{\rho_*\ell_j^d}\ge0 .
\]
So $n_B$ is the sum of the $n_Q$ with $Q\subset B$, and $\sum_Qn_Q=h$. \emph{If $h=0$, all these numbers are zero.}

A block of level $j$ that is read gets the label $f$ with the factor $\cos\alpha_j(u_B)$, or the label $n$ with the factor $\sin\alpha_j(u_B)$. Here $\alpha_j=0$ on $[1-b_j',2+b_j']$ and $\alpha_j=\frac\pi2$ outside of $(1-b_j,2+b_j)$, with the growth in the windows as in \cite[Section 4.1]{M}, so that \cite[(4.1)]{M} holds. A cube with the label $n$ gets one of the finer labels of \cite[Section 3.2]{J}:
\begin{itemize}[leftmargin=1.6em]
\item \emph{mixed}, $Q\in\sfM$, which implies $u_Q\ge\frac b8$, or few, which implies $u_Q\le\frac b4$. A mixed cube is thin, $u_Q\le1-b_1'$, or high, $u_Q\ge2+b_1'$,
\item if few: \emph{occupied}, $Q\in\sfO$, which implies $n_Q\ge\frac1{32}$, or \emph{void}, $Q\in\sfV$, which implies $n_Q\le\frac1{16}$.
\end{itemize}
The angles are functions of $u_Q$ with a Lipschitz constant $C/b$ and of $n_Q$ with a Lipschitz constant $C$. \emph{Each label restricts $u_Q$ or $n_Q$ to an interval, and this remains true for mean values.} Every site $x$ lies in a cube $Q$ with $\chi_Q(x)^2\ge\frac18$, so
\begin{equation}\label{eq:half}
 p_X(x)\le\tfrac12\quad\text{for all sites in void cubes},\qquad\text{and if }p_X(x)>\tfrac12,\ x\in Q,\text{ then $Q$ is not void.}
\end{equation}

\emph{The order of the reading.}
\begin{enumerate}[label=(R\arabic*),leftmargin=2.8em]
\item All blocks of level $k$ are read.
\item If a block of a level $j\ge2$ has been read and has the label $n$, its children are read.
\item A block of a level $j\ge2$ that has been read and has the label $f$ is \emph{deep}, as long as its children have not been read. If a deep block of level $j$ has a distance of at most $\frac12\ell_j$ from a cube that has been read and has the label $n$, its children are read.
\end{enumerate}
We repeat this in a fixed order until nothing more has to be read. Let $\sfF$ be the set of the cubes that have the label $f$ or lie in a deep block, and $\sfN=\sfM\cup\sfO\cup\sfV$. All cubes of $\sfN$ have been read, and
\begin{equation}\label{eq:deep}
 \text{every deep block of level $j$ has a distance of more than $\tfrac12\ell_j$ from $\sfN$.}
\end{equation}
\emph{A cube of $\sfN$ keeps its label for ever. Therefore this order is simpler than the one in} \cite{M}. For $X$ in the support of a leaf let
\[
 \Pay=\sum_{Q\in\sfM}(1+u_Q)+\#\{(Q,Q')\text{ neighbors},\ Q\in\sfF,\ Q'\in\sfO\cup\sfV\}+s_1^{-d}\,\#\sfO ,
\]
and let $\Pay_A$ be the part with cubes in $A$.
\begin{lemma}[Contours]\label{lem:pay}
Let $b$ be small and $M\ge20$ with $4(M+4)s_1\le\ell_2$.
\begin{enumerate}[label=(\alph*),leftmargin=2em]
\item If $B$ of level $j$ has the label $n$ and $u_B\ge\frac12$, then $s_1^{d-1}\Pay_B\ge c\gamma_j\ell_j^{d-1}$.
\item If the children of $B'$ have been read, and if one of them has $u_B\ge\frac12$, then $\Pay_{3B'}\ge1$.
\item Let $r\ge1$. At most $Cr^d\Pay$ cubes of $\sfF$ have a distance of at most $r$ cubes from $\sfN$. At most $Cr^ds_1^d\Pay$ cubes have a distance of at most $r$ cubes from the set $\cC$ that consists of $\sfM\cup\sfO$ and of the cubes of $\sfF$ with a neighbor in $\sfO\cup\sfV$.
\item For a level $j$ let $\sfN_j$ be the set of the blocks of level $j$ with the label $n$, and $\tilde s_B(x)=(1+\dist(x,\supp\chi_B)/s_1)^{-2d-2}$. Then
\[
 \sum_{B\in\sfN_j}\sum_x\tilde s_B(x)\,p_X(x)\le C\sum_{Q\in\sfN}n_Q+C_{s_1}\,\gamma_j^{-1}\ell_j\,\Pay .
\]
\end{enumerate}
\end{lemma}
\begin{proof}
Every block that has been read is a deep block or a cube, or it is the disjoint union of deep blocks of lower levels and of cubes that have been read. So
\begin{equation}\label{eq:kinds}
 \begin{aligned}
 &\text{if $u_B\ge\tfrac12$, then $B$ contains a cube of $\sfF\cup\sfM$,}\\
 &\text{if $B$ has the label $n$, then $B$ contains a cube of $\sfN$.}
 \end{aligned}
\end{equation}
In fact, if all cubes in $B$ belong to $\sfO\cup\sfV$, then $u_B\le\frac b4$. If all belong to $\sfF$, then $1-b_{j-1}\le u_B\le2+b_{j-1}$. This is excluded for the label $n$. A connected set of cubes that contains a cube of $\sfF\cup\sfM$ and a cube of $\sfN$ contains a cube of $\sfM$ or a pair in $\Pay$.

(a) Let $j\ge2$, and let $\phi_\sfF,\phi_\sfM$ be the parts of the volume of $B$ that belong to $\sfF$ and $\sfM$, and $\mathsf m$ the sum of the $u_Q$ over the cubes of $\sfM$ in $B$ times $(s_1/\ell_j)^d$. If $\phi_\sfM+\mathsf m\ge c_1\gamma_j$ with a small absolute constant $c_1$, we are done. Otherwise $u_B\le(2+b_{j-1})\phi_\sfF+\frac b4(1-\phi_\sfF)+c_1\gamma_j\le2+b_{j-1}+c_1\gamma_j<2+b_j'$, and the label $n$ gives $\frac12\le u_B\le1-b_j'$. The first inequality gives $\phi_\sfF\ge\frac1{12}$, and $(1-b_{j-1})\phi_\sfF\le u_B\le1-b_j'$ gives $1-\phi_\sfF\ge\gamma_j$. Now we use the relative isoperimetric inequality in $B$, as in \cite[Lemma 4.1(a)]{M}.

(b) If $B'$ has the label $n$, we apply \eqref{eq:kinds} to $B'$ and to its child. If $B'$ has the label $f$, its children have been read because of a cube of $\sfN$ at a distance of at most $\frac12\ell$ from $B'$, where $\ell$ is the side of $B'$. This cube lies in $3B'$ and belongs to $\sfN$ at the end too.

(c) On a shortest chain of neighbors from a cube of $\sfF$ to $\sfN$ there is a pair in $\Pay$, or its last cube belongs to $\sfM$. The second claim is clear, since $\#\cC\le Cs_1^d\Pay$.

(d) For $x$ in a cube $Q$ the sum of the $\tilde s_B(x)$ over $B\in\sfN_j$ is at most $C(1+D_Q/s_1)^{-d-2}$, where $D_Q$ is the distance of $Q$ from the union of the blocks in $\sfN_j$. This gives the first term for the cubes of $\sfN$. In a cube of $\sfF$ that has been read and in a deep block there are at most $C$ real holes per volume. Every block in $\sfN_j$ contains a cube of $\sfN$ by \eqref{eq:kinds}. So by \eqref{eq:deep} and $\ell_i\ge\ell_j^{10}$ for $i>j$ the number $1+D_Q/s_1$ changes only by a factor $C$ on a deep block of a level $i>j$. Deep blocks of a level $\le j$ lie in one block of level $j$. So it is enough to estimate the sum of $(1+D_{B''}/s_1)^{-d-2}\,v(\sfF\cap B'')$ over the blocks $B''$ of the grid of level $j$, where $v$ is the volume.

\emph{Blocks in $\sfN_j$ and their neighbors.} Let $B_2\in\sfN_j$, and let $B_3$ be $B_2$ or a neighbor of $B_2$. If $\sfF$ has the part $\phi$ of the volume of $B_3$, then
\begin{equation}\label{eq:twoblocks}
 \phi\,\ell_j^d\le C\gamma_j^{-1}\ell_j\,s_1^{d-1}\Pay_{3B_2} .
\end{equation}
In fact, the complement of $\sfF$ has at least the part $\gamma_j$ of the volume of $B_2$, or $\Pay_{B_2}\ge c\gamma_j(\ell_j/s_1)^d$. For $u_{B_2}\ge\frac12$ this was shown in (a), and for $u_{B_2}<\frac12$ it follows from $(1-b_{j-1})\phi_\sfF\le u_{B_2}$. In the second case \eqref{eq:twoblocks} is clear. In the first case we take a cube of $2^d$ blocks in $3B_2$ that contains $B_2$ and $B_3$. (Two neighbors may have only a corner in common.) $\sfF$ and its complement have at least the parts $2^{-d}\phi$ and $2^{-d}\gamma_j$ of its volume. So by the relative isoperimetric inequality it contains at least $c\min(\phi,\gamma_j)(\ell_j/s_1)^{d-1}\ge c\phi\gamma_j(\ell_j/s_1)^{d-1}$ pairs of neighbors $Q\in\sfF$, $Q'\notin\sfF$, and \eqref{eq:twoblocks} follows as in (a).

\emph{The other blocks} have $D_{B''}\ge\ell_j$. We go from $B''$ to a block of $\sfN_j$ with the smallest possible number $i+1$ of steps from a block to a neighbor, $i\ge1$. Let $B_2\in\sfN_j$ be the last block and $B_3$ the one before it. So $D_{B''}\ge i\ell_j$ and $B_3\notin\sfN_j$. So $B_3$ has the label $f$, or it has not been read and lies in a deep block. As in (a) $\sfF$ has at least the part $\frac1{12}$ of the volume of $B_3$, or $\Pay_{B_3}\ge c\gamma_j(\ell_j/s_1)^d$. In both cases $1\le C\gamma_j^{-1}\ell_j^{1-d}s_1^{d-1}\Pay_{3B_2}$, by \eqref{eq:twoblocks} in the first one. Every $B_2$ is used for at most $Ci^{d-1}$ blocks $B''$ with the same $i$, and
\[
 \sum_{i\ge1}i^{d-1}\,\ell_j^d\,(i\ell_j/s_1)^{-d-2}\le C_{s_1} .
\]
The sum of the $\Pay_{3B_2}$ over the blocks $B_2$ is at most $3^d\Pay$. This gives (d).
\end{proof}

\subsection{The price of the labels}
Let $\pi,\tilde\pi$ be independent matchings of $X$ and $\gamma$ the open paths of $\cG(\pi,\tilde\pi)$ as in Corollary~\ref{cor:gain}. For a function $s\ge0$ on $\Lambda$ let
\[
 \sJ_s(X)=\E_X\sum_\gamma s(m(\gamma))\,\abs{D(\gamma)} .
\]
It is linear in $s$, and $\sM(X)\ge c\,\sJ_{\sm}(X)$ by \eqref{eq:gain}. If $0\le s\le1$ and $p_X\le\frac12$ on the support of $s$, then
\begin{equation}\label{eq:split}
 \sum_xs(x)\,p_X(x)\le2\,\sJ_s(X) .
\end{equation}
\emph{So a real hole that is divided between many places pays with the energy $U$ of a doublon.} For $X$ in the support of a leaf and the indicator $\one_\sfV$ of the void cubes this gives
\begin{equation}\label{eq:voidholes}
 \sum_{x\text{ in void cubes}}p_X(x)\le2\,\sJ_{\one_\sfV}(X),\qquad\sum_{Q\in\sfV}n_Q\le2\,\sJ_{\one_\sfV}(X)+Cs_1^{2d}\,\Pay .
\end{equation}
The first claim is \eqref{eq:half} and \eqref{eq:split}. For the second one we need the sites in $\supp\chi_Q$, $Q\in\sfV$, that do not lie in void cubes. They lie in cubes of $\sfM\cup\sfO$, or in cubes of $\sfF$ with a neighbor in $\sfV$, which have been read by \eqref{eq:deep}. The real holes in the cubes of $\sfM$ are at most $Cs_1^d\sum u_Q$, and there are at most $Cs_1^d$ in each of the others, whose number is at most $Cs_1^d\Pay$.

At a node with the angle $\beta(X)$ let
\[
 \mathsf p(X)=R^2\Big[\tfrac12\sum_{X'}\big(\beta(X)-\beta(X')\big)^2+2\sum_S\Big(\norm{Z'_S}\osc'_S\beta(X)^2+\norm{Z''_S}\osc_S\beta(X)^2\Big)\Big]
\]
be its price. $X'$ runs over the configurations that one hop of a hole or of a doublon, that is, one $V_{0,xy}$, can produce from $X$. The number of the doublons is the same in $X$ and $X'$. $\osc_S\beta(X)$ is the largest difference of two values of $\beta$ on the configurations that are equal to $X$ outside of $S$ and have the same charge in $S$ as $X$. For $\osc'_S\beta(X)$ we take only those that also have the same number of doublons in $S$ as $X$. With this price \cite[Lemma 5.1]{M} holds for every function $\beta$ of the configuration. In its proof one subtracts from $\beta$ a reference value $\beta_0$ that commutes with the operator, namely the value of $\beta$ at one configuration that is chosen as a function of $X$ outside of $S$ and of the charge in $S$. For $Z'_S$ it may depend on the number of the doublons in $S$ too, because $Z'_S$ conserves this number by (Z1). Nothing else changes.
\begin{lemma}[The price of a node]\label{lem:price}
Let $s_1\ge s(b,c_5)$ and $R\ge R(b,c_5,s_1)$. For every $j$, every block $B$ of level $j$ and $\beta=\alpha_j(u_B)$ we have $\mathsf p(X)=0$ if $u_B<\frac12$, and always
\[
 \mathsf p(X)\le\ell_j^{-2d}K_j^2\big(\sin^2\beta+\varepsilon_j^2\big)\Big\{Cs_1^{-2}\ell_j^d+C_{s_1}R^2\Big[\sJ_{\tilde s_B}(X)+\varepsilon J\sum_x\tilde s_B(x)p_X(x)\Big]\Big\} .
\]
\end{lemma}
\begin{proof}
We use Lemma~\ref{lem:count} with $g=\chi_B^2$. For two changes one after the other we use the lemma for each of them. For a move we compare the laws of the matchings by the change of the weights in Lemma~\ref{lem:local}(a). If pairs are removed, we take the condition that the larger matchings contain the pairs $\beta$, with Lemma~\ref{lem:local}(c). Additions are estimated below.

\emph{Moves.} The first term in Lemma~\ref{lem:count}(a) is the one of the $t$--$J$ model, with an additional factor $p_X(y)^2\le p_X(y)$. So by the proof of \cite[Lemma 3.2]{J} the sum over the hops of these terms is at most $C(s_1R)^{-2}n_B+C(s_1R)^{-4}(\ell_jR)^{d-1}$. For $\osc'_S$ only configurations count that are obtained from $X$ by at most $C$ moves in $S$. The norms of the $Z'_S$ add up to at most $CJ$ at every site, and these terms are smaller. In the second term $(g(m)-g(\tilde m))^2\le\tilde s_B(m)+\tilde s_B(\tilde m)$. $m(\gamma)$ and $\tilde m(\gamma)$ have the same law. A path with $D(\gamma)\ne\emptyset$ has at most $3\abs{D(\gamma)}$ defects. So the sum over all $y$ is at most $C\sJ_{\tilde s_B}(X)$.

\emph{Creation and annihilation of pairs.} If $X=X_1\cup B_1$ and $X'$ is obtained from $X_1$ by moves, Lemma~\ref{lem:count}(b) gives in the same way at most $CJ\,\sJ_{\tilde s_B}(X)$ in the sum. If $X'=X_1\cup B_1$ and $X_1$ is obtained from $X$ by moves, we need the sum over $B_1$ of $\E_{X\cup B_1}\sum_{\gamma\cap B_1\ne\emptyset}\tilde s_B(m(\gamma))$. We use the random set of Section~\ref{sec:chain} with the seeds $\sm=\frac14\tilde s_B$ and $\sP=0$. If $m(\gamma)$ is a seed, then $\gamma\subset S_1$, as in the proof of Corollary~\ref{cor:gain}, and at most $2s_0$ paths meet $B_1$. So this sum is at most $C\sum_{B_1}\Prob_{X\cup B_1}(S_1\cap B_1\ne\emptyset)$, and by Lemma~\ref{lem:insert}, used for $S_0$ and for the first step, it is at most $C\,\E_X\abs{S_1}+C\sum\tilde s_Bp_X\le C\sJ_{\tilde s_B}(X)+C\sum\tilde s_Bp_X$. Here we have used Lemma~\ref{lem:holes} and $\E_X\abs{D(S_1)}=\frac14\sJ_{\tilde s_B}(X)$. These changes occur only in $\osc_S$, so only for the operators $Z''_S$, and their norms add up to at most $\varepsilon J$ at every site.

\emph{The angle.} All changes $\delta$ of $u_B$ are at most $C\ell_j^{-d}$. So the angle does not change if $u_B<\frac12$ or $u_B>4$. By \cite[(4.1)]{M} the square of the change of the angle is at most $3K_j^2\delta^2e^{2K_j\delta}(\sin^2\beta+\varepsilon_j^2)$. We have $\delta^2\le2\delta_1^2+2\delta_2^2$ for the two terms in Lemma~\ref{lem:count}, where $K_j\delta_1\le1$ for large $R$. If $\delta_2\le K_j^{-1}$, the exponential is at most $C$. If not, we get at most $CK_j^2\delta_2^2\exp(CK_j\ell_j^{-d})\le C_{s_1}K_j^2\delta_2^2$ with $C_{s_1}=C\exp(Cs_1^{1/2})$, since $K_j\ell_j^{-d}\le s_1\ell_j^{-1/2}$. So the first term in the bracket has a constant that does not depend on $s_1$, and the others may depend on it. We multiply with $R^2(\rho_*\ell_j^d)^{-2}$, and use $u_B\le4$ in the first term.
\end{proof}
Now we define the seeds of a leaf $\lambda$. Let $\tilde s_\sfN(x)=(1+\dist(x,\sfN)/s_1)^{-d-2}$. So $\sum_{Q\in\sfN}\tilde s_Q\le C\tilde s_\sfN$. Let
\begin{equation}\label{eq:seeds}
 s_\lambda(x)=s_1^{-d-2}\,\tilde s_\sfN(x)+U^{-1/2}\sum_j\sum_BK_j^2\ell_j^{-2d}\big(\one(B\text{ has the label }n)+\varepsilon_j^2\big)\,\tilde s_B(x) ,
\end{equation}
where $B$ runs over the blocks of level $j$ that have been read. They depend on the leaf only. Since $K_j^2\ell_j^{-2d}\le2^{-j}s_1$, we have $s_\lambda\le\frac12$ for large $s_1$ and then large $R$. All these functions satisfy (S1) with the same constants and with $\varkappa=C/(s_1R)$.
\begin{proposition}[The price of a leaf]\label{prop:chain}
Let $b$, $M$, $c_4>0$ be given, $c_5\le c(c_4)$, and then $s_1\ge s(b,M,c_4,c_5)$. There are numbers $a_j$, which depend only on $d$, $b$, $c_5$, $s_1$, $j$ and $\ell_j$, with $a_j\ell_j^q\to0$ as $j\to\infty$ for every $q$, such that for $R\ge R(b,M,c_4,c_5,s_1)$, all $k$ and all normalized states $f$ of a charge $h\ge0$
\[
 \cE_\Lambda(f)\ge\sum_\lambda\Big[\cE_\Lambda(\theta_\lambda f)-\sum_X\norm{\theta_\lambda f(X)}^2\Big(c_4s_1^{d-1}\Pay(\lambda,X)+c_4R^2U\,\sJ_{s_\lambda}(X)\Big)\Big]-a_kh ,
\]
and on the support of the leaf
\begin{equation}\label{eq:seedprice}
 \big(s_1^{-2}+\varepsilon R^{-d}\big)\sum_xs_\lambda(x)\,p_X(x)\le c_4s_1^{d-1}\Pay+c_4R^2U\,\sJ_{s_\lambda}(X)+a_kh .
\end{equation}
\end{proposition}
\begin{proof}
Let $a_j=C_{s_1}K_j^2\ell_j^{-d}\varepsilon_j^2$, where $C_{s_1}=\exp(C_8s_1^{1/2})$ is larger than all constants $C_{s_1}$ that occur in the following. We have $\varepsilon_j^2\le3e^{-K_j\gamma_j/6}$ and $K_j\gamma_j=(c_52^{-j}\gamma_j^3)^{1/2}\ell_j^{d-1/2}s_1$. So for given $b$ and $c_5$ the exponent $K_1\gamma_1$ is at least $c_{b,c_5}s_1^{d+1/2}$, which is much larger than $s_1^{1/2}$, and $K_j\gamma_j\ge\ell_j\ge s_1^{10}$ for $j\ge2$ and large $s_1$. Since $\ell_{j+1}\le\ell_j^{100}$,
\begin{equation}\label{eq:ajsum}
 a_j\ell_j^q\to0\ \text{ for every $q$, and }\sum_{j\ge1}a_j\ell_{j+1}^d\text{ is as small as we like for large $s_1$.}
\end{equation}

We begin with \eqref{eq:seedprice}. \emph{The first part of $s_\lambda$.} For the cubes of $\sfF$ that have been read and for the deep blocks the numbers $n_Q$ and $n_B$ are at most $3\rho_*$ times the volume. Since $\chi_Q^2\ge\frac18$ on $Q$, the sum of $p_X(x)$ over the sites of such a cube or block is at most $C_d\rho_*$ times its volume. By \eqref{eq:deep} $\tilde s_\sfN$ changes only by a factor $C$ on a deep block. At most $Cr^d\Pay$ cubes of $\sfF$ have a distance of at most $r$ cubes from $\sfN$, and $\sum_{r\ge1}r^d\cdot r^{-d-3}\le C$. So the cubes of $\sfF$ contribute at most $Cs_1^d\Pay$ to $\sum\tilde s_\sfN p_X$. The cubes of $\sfM$ contribute at most $Cs_1^d\sum u_Q$, and each cube of $\sfO$ at most $Cs_1^d$, which is $Cs_1^{2d}$ times its part in $\Pay$. With the factor $s_1^{-2}s_1^{-d-2}$ this is at most $Cs_1^{d-4}\Pay$, which is small compared with $s_1^{d-1}\Pay$. In void cubes $p_X\le\frac12$ by \eqref{eq:half}. So by \eqref{eq:split} the sum of $s_\lambda p_X$ over the void cubes is at most $2\sJ_{s_\lambda}$, and it is paid by $R^2U$. \emph{The blocks with the label $n$.} Since $K_j^2\ell_j^{-2d}=c_52^{-j}\gamma_j\ell_j^{-1}s_1^2$, Lemma~\ref{lem:pay}(d) gives at most
\[
 C_{s_1}U^{-1/2}\sum_j2^{-j}\Big[\sum_{Q\in\sfN}n_Q+\Pay\Big]\le C_{s_1}U^{-1/2}\Big[\Pay+\sum_{Q\in\sfV}n_Q\Big] ,
\]
and since $s_\lambda\ge s_1^{-d-2}$ on the void cubes, this is by \eqref{eq:voidholes} at most $C_{s_1}U^{-1/2}(\Pay+\sJ_{s_\lambda})$. \emph{The terms with $\varepsilon_j^2$.} The blocks with the label $n$ are contained in the last case. Let $B$ have the label $f$, so $u_B\ge\frac12$. Since $\sum_B\tilde s_B\le C$ for the blocks of one level, the level $k$ contributes at most $a_kh$. Let $j<k$. Then $B$ is a child of a block $B'$ with $\Pay_{3B'}\ge1$ by Lemma~\ref{lem:pay}(b), and there is a cube of $\sfN$ in $3B'$. By \eqref{eq:deep} a deep block at the distance $D$ from $B'$ has a side of at most $C(D+\ell_{j+1})$. So on such a block, if $D\ge\ell_{j+1}$, the function $\sum_{B\subset B'}\tilde s_B$ changes only by a factor $C$, and for $D<\ell_{j+1}$ it contains at most $C\ell_{j+1}^d$ real holes. Therefore $\sum_x\sum_{B\subset B'}\tilde s_B(x)p_X(x)$ is at most $C_{s_1}\ell_{j+1}^d$, plus the part of the cubes of $\sfM$, which is at most $C_{s_1}\Pay$ in the sum over all $B'$. So the level $j$ contributes at most $a_j\ell_{j+1}^d\Pay$, and we use \eqref{eq:ajsum}.

\emph{The prices.} Let $B$ be a block that is read at a node $\mathfrak n$. $\theta_{\mathfrak n}^2\sin^2\beta$ is the sum of $\theta_\lambda^2$ over the leaves after $\mathfrak n$ in which $B$ has the label $n$, and $\theta_{\mathfrak n}^2$ is the sum over all leaves after $\mathfrak n$. So the sum of the terms with $\sJ_{\tilde s_B}$ in Lemma~\ref{lem:price} over all nodes is in the leaf $\lambda$ at most $C_{s_1}R^2U^{1/2}\sJ_{s_\lambda}(X)$. This is small compared with $R^2U\sJ_{s_\lambda}$. The terms with $\varepsilon J$ are together at most $C_{s_1}U^{1/2}R^2\varepsilon J\sum s_\lambda p_X$. Since $U^{1/2}R^2J=2R^{1-d/2}$ and $\varepsilon\to0$, this is less than $s_1^{-2}\sum s_\lambda p_X$, and we use \eqref{eq:seedprice}. The first term in the bracket of Lemma~\ref{lem:price} occurs only if $u_B\ge\frac12$. For the label $n$ it is at most $Cc_52^{-j}\gamma_j\ell_j^{d-1}\le Cc_52^{-j}s_1^{d-1}\Pay_B$ by Lemma~\ref{lem:pay}(a). The part with $\varepsilon_j^2$ is at most $a_j\ell_j^d$ for each block with $u_B\ge\frac12$. For $j<k$ these are children of blocks $B'$ with $\Pay_{3B'}\ge1$, so they cost at most $Ca_j\ell_{j+1}^d\Pay$, and we use \eqref{eq:ajsum}. For $j=k$ each of them contains at least $\frac12\rho_*\ell_k^d$ real holes, so they cost at most $Ca_kh$.

\emph{The finer labels.} All changes of $n_Q$ are bounded, and all changes of $u_Q$ are at most $Cs_1^{-d}$. So the node with thin or high has no price. The node with mixed or few has at most the price
\[
 C_bs_1^{-2d}\Big\{Cs_1^{d-2}+C_{s_1}R^2\Big[\sJ_{\tilde s_Q}+\varepsilon J\sum\tilde s_Qp_X\Big]\Big\},
\]
and only if $u_Q\ge\frac b9$. Then $Q$ belongs to $\sfM$ or $\sfO$, and $s_1^{d-1}\Pay_Q\ge s_1^{-1}$ is much larger than $C_bs_1^{-d-2}$. At the node with occupied or void we distinguish the two terms in Lemma~\ref{lem:count}. The first one changes $n_Q$ by at most $C/(s_1R)$. So if $n_Q\notin[\frac1{40},\frac1{15}]$, then the angle changes only if the second term is at least a constant, and the price is at most $C_{s_1}R^2[\dots]$ with the same bracket. If $n_Q\in[\frac1{40},\frac1{15}]$, there is in addition the price $Cs_1^{-2}$ of the first term. Let this be the case. If $p_X(x)>\frac12$ for a site $x$ of $\supp\chi_Q$, then by \eqref{eq:half} the cube of $x$, which is $Q$ or a neighbor, is not void. As in \cite[Proposition 3.4, (iii)]{J} we have $s_1^{d-1}\Pay_{3Q}\ge s_1^{-1}$, which is much larger than $s_1^{-2}$. If $p_X\le\frac12$ on $\supp\chi_Q$, then $\frac1{40}\le n_Q\le\sum_{\supp\chi_Q}p_X\le2\sJ_s$ with the function $s=\one_{\supp\chi_Q}$ by \eqref{eq:split}, so the price $Cs_1^{-2}$ is at most $C_{s_1}\sJ_s$. We add up these bounds for all such $Q$. The sets $\supp\chi_Q$ overlap at most $C$ times, and $s_\lambda\ge cs_1^{-d-2}$ on them, so $\sum_Q\one_{\supp\chi_Q}\le Cs_1^{d+2}s_\lambda$, and the sum is at most $C_{s_1}\sJ_{s_\lambda}$. In all cases the brackets with $R^2$ are paid by $R^2U\sJ_{s_\lambda}$ and with \eqref{eq:seedprice}, because $\sum_{Q\in\sfN}\tilde s_Q\le C\tilde s_\sfN\le Cs_1^{d+2}s_\lambda$.
\end{proof}

\section{The energy of a leaf}\label{sec:leaf}
\begin{proposition}\label{prop:leaf}
There are constants $b_*,c_*,c_6>0$, \emph{which depend only on $d$}, with the following property. For every $b\le b_*$ there are $M$ and $c_4^*>0$, for all $c_4\le c_4^*$ and $c_5\le c(c_4)$ as in Proposition~\ref{prop:chain} there is $s_*$, and for every $s_1\ge s_*$ there is $R_*$, such that for $R\ge R_*$, every number $k$ of levels, every leaf $\lambda$ and every normalized state $f$ of a charge $h\ge0$ on the support of the leaf
\[
 \cE_\Lambda(f)\ge c_*b^{(d-1)/d}s_1^{d-1}\langle\Pay\rangle_f+\tfrac12g\,v(\sfF_M)+c_6R^2U\,\langle\sJ_{s_\lambda}\rangle_f-Ca_kh-o(1)V\qquad(L\to\infty).
\]
Here $g=(m-m_0)(\nu-2b)\rho_*\ge0$, and $v(\sfF_M)$ is the volume of the cubes of $\sfF$ with a distance of more than $M$ cubes from $\sfN$. For a fixed $k$ the $o(1)$ is uniform in the leaves and in $f$.
\end{proposition}
The rest of this section is the proof. The constants are chosen in the order $b$, $w$, $\eta$, $M$, $c_4$, $c_5$, $s_1$, $\delta$, $n_0$, $\tau_0$, $R$ as in \cite[Section 8]{M}, and $\epsilon_R$ denotes numbers that go to zero as $R\to\infty$ for fixed values of the other constants. We write $\Pay$ for $\langle\Pay\rangle_f$. \emph{We prove two lower bounds for the same number $\cE_\Lambda(f)$ and take their mean.}

\subsection{First bound: the operator inequality}
Let $\cN$ be the union of the cubes with a distance of at most $M+2$ cubes from the set $\cC$ of Lemma~\ref{lem:pay}(c). All cubes in $\cN$ have been read by \eqref{eq:deep}, and $\abs\cN\le C_{s_1,M}\Pay$. We use Proposition~\ref{prop:clean} with $\sm=s_\lambda$ and with $\sP$ from \eqref{eq:seedN} for this set $\cN$. We call a pair $(x,y)$ \emph{long}, if $\sP(x,y)\ge\frac12\cdot2^{-d-1}$. By \eqref{eq:seedN}
\begin{equation}\label{eq:long}
 \begin{aligned}
 &\text{every pair with a defect in $\cN$ or at a lattice distance of at most $2$ from $\cN$,}\\
 &\text{and every pair that crosses $\cN$, is long,}
 \end{aligned}
\end{equation}
where a pair crosses $\cN$ if a shortest straight segment from $x$ to $y$ in the torus meets $\cN$. (Here the pairs belong to configurations of $f$, so their two sites are different, and $1+\dist(x,\cN)\le3+\abs{x-y}\le2(1+\abs{x-y})$.) Let
\[
 \mathfrak X=R^2U\Big\langle\E_X\,\#\{\text{long pairs in }\pi\}+\sum_{x\in\sfV}p_X(x)\Big\rangle_f .
\]
By \eqref{eq:zero}, \eqref{eq:gain}, \eqref{eq:voidholes} and \eqref{eq:seedprice}, since $R^2\varepsilon J\sum_x\bs(x)\le C\varepsilon\abs\cN\le\epsilon_R\Pay$,
\begin{equation}\label{eq:bound1}
 \cE_\Lambda(f)\ge c\,R^2U\langle\sJ_{s_\lambda}\rangle_f+c_{s_1}\mathfrak X-Cc_4s_1^{d-1}\Pay-Ca_kh-o(1)V ,
\end{equation}
if $c_4$ is small, depending on $d$ only. \emph{The constant $c$ in the first term comes from Proposition~\ref{prop:clean} and \eqref{eq:gain}. It depends only on $d$, and not on $s_1$. Only $c_{s_1}$ depends on $s_1$.} \emph{All errors in the second bound that come from doublons near the contour, from holes that are not real, from pairs that cross a surface, and from real holes in void cubes have the form $C_{s_1,M}R^2$ times the numbers of these pairs and holes, that is, $C_{s_1,M}R^2\cdot\mathfrak X/(R^2U)$. So they are at most $\epsilon_R\mathfrak X$.} In particular, for a cube $Q$ with a distance of at most $M+1$ cubes from $\cC$, for which $\supp\chi_Q$ lies in $\cN$,
\begin{equation}\label{eq:allholes}
 0\le\Big\langle\sum_x\chi_Q(x)^2\sh_x\Big\rangle_f-\langle n_Q\rangle_f=\Big\langle\sum_x\chi_Q(x)^2\sh_x\,(1-p_X(x))\Big\rangle_f\le C R^{-2}U^{-1}\mathfrak X ,
\end{equation}
also for the sum over all these $Q$, because $1-p_X(x)$ is the probability that the hole $x$ has a partner.

\subsection{Second bound: three regions}
In this and the next section the distance of a cube from a set of cubes and from the boundary of such a set is a number of cubes. Let $\dist(Q)$ be the distance of a cube $Q\in\sfF$ from $\sfN$, and $\dist(Q)=0$ for $Q\in\sfN$. For $10\le r\le M-10$ let $\mathcal O_r$ be the union of the cubes of $\sfF$ with a distance of more than $r$ cubes from $\sfN$, and let $\mathcal O^v$ be the union of the void cubes for which all cubes at a distance of at most $10$ are void. As in \cite[Section 8.2]{M} let $I$ be the random set of \cite[Section 7]{M} for $\mathcal O_r$, $A=\mathcal O^v+\tau^e$ with an independent vector $\tau^e$, and $Y=\Lambda\setminus(I\cup A)$. All cubes at a distance of at most $5$ from the boundary of $\mathcal O_r$ belong to $\sfF$ and have been read, and those at a distance of at most $5$ from the boundary of $\mathcal O^v$ are void. For the sets $\partial\mathcal O$ of the cubes at a distance of at most $3$ from the boundary
\begin{equation}\label{eq:boundary}
 \#\partial\mathcal O_r\le Cr^d\Pay,\qquad\#\partial\mathcal O^v\le Cs_1^d\Pay .
\end{equation}
\emph{The sets $Y$, $\partial\mathcal O_r$ and $\partial\mathcal O^v$ lie in $\cN$.} In fact, a cube of $\sfF$ with $\dist(Q)\le r+5\le M-5$ has a distance of at most $M-4$ from $\cC$, as in the proof of Lemma~\ref{lem:pay}(c). The cubes of $\sfM\cup\sfO$ belong to $\cC$. A void cube outside of $\mathcal O^v$ has a distance of at most $10$ from a cube that is not void. On a chain to this cube the first cube that is not void lies in $\sfM\cup\sfO$, or in $\sfF$ with a void neighbor. So it belongs to $\cC$. The vector $\tau^e$ and the $3$ cubes at the boundary of $\mathcal O^v$ add at most $5$ to the distance, and $10+5\le M$.
We have $\cE_\Lambda(f)=\cE_I(f)+\cE_A(f)+\cE_Y'(f)$, where $\cE'_Y$ contains all bonds and sets $S$ that do not lie in $I$ or in $A$, and the sites in $Y$. All energies are taken with the chemical potential $m_0$.

\emph{The void region.} We use \cite[Proposition 6.1]{M} with $\vk=0$, $\mu=m_0$, for the set $\mathcal O^v$, and for $\Phi$ the state of the lowest energy of the charge zero. We have $p_\mu=o(1)$ by \eqref{eq:p}, and $\langle h_\Lambda\rangle_\Phi=\langle D_\Lambda\rangle_\Phi\le CR^{-2}U^{-1}V$ by \cite[(3.3)]{M}. So
\[
 \E\,\cE_A(f)\ge-\frac C{s_1}\sum_{Q\in\partial\mathcal O^v}\langle h_Q+D_Q\rangle_f-\epsilon_Rs_1^{d-1}\#\partial\mathcal O^v-o(1)V\ge-\epsilon_R\mathfrak X-\epsilon_R\Pay-o(1)V .
\]
In fact, the holes in $\partial\mathcal O^v$ are real holes in void cubes or holes of long pairs. \emph{The undoped region is cut at a cost of the order $\varepsilon+\frac1R$ per area. This is allowed only around the real holes. Around a cube of $\sfO$ with a single hole it costs at most $C(\varepsilon+\frac1R)s_1^{d-1}$, and this cube pays $c/s_1$. This is much more, because $R$ is chosen after $s_1$.}

\emph{The full region.} We use \cite[Proposition 7.1]{M} with $\vk=0$, with the chemical potential $m$, for the state $\hat f$ that is defined below in place of $\Psi$, and with states $\Phi$ of the charge density $\rho_0+o(1)$ and the energy $\cE_\Lambda^m(\Phi)=(-p+o(1))V$. As in \cite[(8.6)]{M} we get
\begin{multline*}
 \E\,\cE_I^m(f)\ge-p\,\E\abs I-C_1\Big(\frac1w+b\Big)s_1^{d-1}\#\partial\mathcal O_r\\
 -\frac{C_w}{s_1}\sum_{Q\in\partial\mathcal O_r}\min\big(\gamma(Q),s_1^d\big)-\epsilon_R\mathfrak X-o(1)V .
\end{multline*}
Here $C_1\nu_\emptyset(\Phi^\circ)\le2C_1\nu$ is contained in $C_1b$, and for the number $V_\emptyset(Q)$ we use that for given labels of the spins the mean number of the holes in a cube of $\sfF$ is at least the one of the real holes, so at least $(1-2b)\rho_*s_1^d$. Now $\cE_I(f)=\cE_I^m(f)+(m-m_0)\langle q_I\rangle_f$. For every matching $\pi$ the charge of $I$ is the number of the marks in $I$, plus the number of the pairs with only the hole in $I$, minus the number of the pairs with only the doublon in $I$. The last ones cross the boundary of $I$, which lies in $\cN$, so they are long. So
\[
 \langle q_I\rangle_f\ge\Big\langle\sum_{x\in I}p_X(x)\Big\rangle_f-R^{-2}U^{-1}C\mathfrak X\ge(1-2b)\rho_*\abs I-Cs_1^d\#\partial\mathcal O_r-R^{-2}U^{-1}C\mathfrak X ,
\]
because the labels bound the number of the real holes in each deep block and in each cube of $\sfF$ from below. With $p\le(m-m_0)(1-\nu)\rho_*$ and $(1-2b)-(1-\nu)=\nu-2b$
\begin{equation}\label{eq:gainI}
 -p\abs I+(m-m_0)\langle q_I\rangle_f\ge g\,v(\mathcal O_r)-C(m-m_0)s_1^d\#\partial\mathcal O_r-\epsilon_R\mathfrak X .
\end{equation}
\emph{If $m_0<m$, a full region has a positive energy per volume.} Since $m-m_0\le\epsilon_R$, the second term is at most $\epsilon_R\Pay$.

\subsection{Second bound: the region near the contour}
This is \cite[Section 8.3]{M} with the void region in place of the low one. We go through the steps.

\emph{The states.} Let $v(x)$ be the distance of the point $x$ from $A$, in units of $R$. $\hat f$ is obtained from $f$ as in \cite[Section 8.2]{M}: at the sites of $A$ and at the sites of $Y$ with $v\le3$ the doublons are replaced by electrons with spin up, the holes in $Y$ with $v\le2$ are removed with the function $\vartheta(v)$ of \cite[(6.1)]{M}, the state in $A$ is replaced by a product state without holes, by operators that belong to a basis of $A$ in which the places of the holes and doublons are definite. The configuration in $A$ and all places outside of $A$ are recorded. $f^1=(\hat f)^\circ$ is the state without doublons that belongs to it. $\hat f$ and $f$ have the same restriction to $\{x\notin A:v(x)>3\}$, which contains $I$, all cubes of $\sfF\cup\sfM\cup\sfO$ and their neighbors. $\hat f$ and $f^1$ do not depend on $r$ and on the surface of $I$. \emph{All labels of the spins, all types of cells and all one-body operators belong to $f^1$.} Let $X$ be the configuration of $f$. \emph{The labels $\sigma$ of the spins in $f^1$ and $X$ have a joint law.} In fact, $f^1$ is obtained from $f$ by operators, one for every record, each of which maps a component $f(X)$ to a component with one configuration $X^1$, and $X$ is determined by $X^1$ and the record. The operators that measure $\sigma$ in $f^1$ commute with the functions of $X^1$ and do not act on the record. So the corresponding effects for $f$, which we get by carrying them back, commute with the functions of $X$. Outside of the set where $v\le3$ the holes of $X^1$ and of $X$ are the same. So for given $\sigma$ the mean number of the real holes $n_Q(X)$ lies in the interval that belongs to the label of $Q$, and the mean number of all holes, with the weight $\chi_Q^2$, is larger by the mean number of the holes with a partner.

\emph{To the $t$--$J$ model.} \cite[(8.9)]{M} holds with $\epsilon_R\mathfrak X$ in place of $\epsilon_R\DD$, because all doublons in $\cN$ belong to long pairs. The removal of the holes near $A$ costs at most $C\langle h_{\{v\le3\}}\rangle\le\epsilon_R\mathfrak X$, as in the void region.

\emph{The reduction to one hole and the collar.} \cite[(8.10)]{M} and \cite[(8.11)]{M} hold with $\sY=\cN\setminus A$, with $m_0$ in place of $m$, and with the same proofs. The errors per volume, which are $C\tau_0+\epsilon_R$ and $\delta$, occur only in $\cN$, and $\abs\cN\le C_{s_1,M}\Pay$. The numbers of the holes in $\cN$ are at most $C_{s_1,M}\Pay+\epsilon_R\mathfrak X$ by \eqref{eq:allholes}.

\emph{The gain.} We take $r$ random with the probabilities $c2^{-r}$ as in \cite[Section 8.4]{M}. Let $Q$ be a cube of $\sfM\cup\sfO$ or a cube of a pair in $\Pay$ that is not near a place with much kinetic energy, that is, not in the set $\cY_r^+$ there. For given labels $\sigma$ let $u_\sigma=\Tr\chi_Q\Gamma\chi_Q/(\rho_*s_1^d)$, let $\bar u_\sigma$ be the mean of $u_Q(X)$, and $t_\sigma$ the mean number of the holes in $\supp\chi_Q$ that lie outside of $\Omega_\sigma$ or have a partner, divided by $\rho_*s_1^d$. Then $\abs{u_\sigma-\bar u_\sigma}\le t_\sigma$, and as in \cite[(8.15)]{M}, with \eqref{eq:allholes},
\[
 \E_*t_\sigma\le\epsilon_R\,\cK_Q+C\,\Big\langle\sum_{x\in\supp\chi_Q}\sh_x(1-p_X(x))\Big\rangle_f .
\]
If $t_\sigma\le c\min(b,s_1^{-d})$, we use \cite[Lemma 4.4]{J} for the pair $(\Gamma_r,P_r)$ of the collar:
\begin{itemize}[leftmargin=1.6em]
\item (a) for a mixed cube, thin or high, with the gain $cb^{(d-1)/d}(1+u_\sigma)s_1^{d-1}$,
\item (b) for a pair of neighbors $Q\in\sfF$, $Q'\in\sfO\cup\sfV$, where $u_\sigma\ge1-2b$ and $u'_\sigma\le\frac b3$, with the gain $cs_1^{d-1}$,
\item (c) for an occupied cube, where $\Tr\chi_Q\Gamma\chi_Q\ge\frac1{32}-Ct_\sigma s_1^d\ge\frac1{64}$ and $u_\sigma\le\frac b3$, with the gain $c/s_1$.
\end{itemize}
For the other $\sigma$ we lose at most $C_{b,s_1}t_\sigma$, as in \cite{J,M}. So the gain is at least $4c_*b^{(d-1)/d}s_1^{d-1}\Pay$, up to $\delta C_{s_1,M}\Pay+\epsilon_R\mathfrak X$ and up to the terms of $\Pay$ that belong to cubes in $\cY_r^+$. These, the second part of the gain $c_w\sum g(Q)$ and the prices at the boundary of $I$ are treated as in \cite[Section 8.4]{M}, word for word, with the numbers $\dist(Q)$ defined above. The contributions at the boundary of $A$ have been estimated above by $\epsilon_R\Pay+\epsilon_R\mathfrak X$. \emph{So there is no term $s_1^{d-1}\#\partial\mathcal O^v$ without a small factor.} (In particular all cubes of $\sfN$ with much kinetic energy belong to the set $\cY_r$ there, for every $r$.) For $d=2$ there are the additional terms with $(\cD_Q)_+$ and $CM^2\Pay$, as there. (The second one counts cubes of $\sfF$ only, so Lemma~\ref{lem:pay}(c) gives it without a factor $s_1^2$.)

Together, after the mean over $r$ and the surfaces, with $v(\mathcal O_r)\ge v(\sfF_M)$,
\begin{equation}\label{eq:bound2}
 \cE_\Lambda(f)\ge3c_*b^{(d-1)/d}s_1^{d-1}\Pay+g\,v(\sfF_M)-\epsilon_R\mathfrak X-o(1)V .
\end{equation}
We take the mean of \eqref{eq:bound1} and \eqref{eq:bound2}, with $c_4^*$ small depending on $d$ and $c_*b^{(d-1)/d}$, and $R$ so large that $\epsilon_R\le c_{s_1}$. This proves Proposition~\ref{prop:leaf}. \qed

\section{The energy is linear from density zero}\label{sec:end}
\begin{theorem}\label{thm:zero}
Let $d=2$ or $3$. For every $0<\nu<1$ there is $U_\nu$ such that for every fixed $U\ge U_\nu$ there is a number $m_U$ with
\[
 e_U(\delta)=m_U\,\delta\qquad\text{for all }0\le\delta\le(1-\nu)\rho_*R^{-d} .
\]
\end{theorem}
\begin{proof}
If the claim holds for one $\nu$, it holds for every larger one. So we may assume that $\nu/8\le b_*$. Let $f$ be a state with the charge $h$, $h/V\to\rho\in(0,\rho_0]$, and with the lowest energy, so $\cE_\Lambda(f)=(E(\rho)-m_0\rho+o(1))V$. We use Proposition~\ref{prop:chain} and, for every leaf, Proposition~\ref{prop:leaf}, with $c_4\le c_4^*$ and $c_4\le\frac14\min(c_*b^{(d-1)/d},c_6)$. This is possible, because these numbers do not depend on $c_5$ and $s_1$, which are chosen later. So the leaf estimate pays twice the terms with $c_4$. Let $\E$ be the mean over the leaves and the configurations with the weights $\norm{\theta_\lambda f(X)}^2$. Then with $c_7>0$, which does not depend on $k$ and $U$ (since $R^2U\ge1$),
\begin{equation}\label{eq:sumup}
 \cE_\Lambda(f)\ge c_7\,\E\big[\Pay+g\,v(\sfF_M)+\sJ_{s_\lambda}\big]-Ca_kh-o(1)V .
\end{equation}

\emph{The number of the real holes.} We have $h=\sum_Qn_Q(X)$ for every $X$. The cubes of $\sfM$ and $\sfO$ contribute at most $C_{s_1}\Pay$. The void cubes contribute at most $C_{s_1}(\Pay+\sJ_{s_\lambda})$ by \eqref{eq:voidholes} and since $s_\lambda\ge s_1^{-d-2}$ on the void cubes. The cubes of $\sfF$ with a distance of at most $M$ cubes from $\sfN$ have been read, and contribute at most $3\rho_*s_1^d\cdot CM^d\Pay$. All other cubes of $\sfF$ contribute at most $3\rho_*v(\sfF_M)$, because the deep blocks belong to $\sfF_M$ by \eqref{eq:deep}. So
\[
 h\le3\rho_*v(\sfF_M)+C_{s_1,M}\big(\Pay+\sJ_{s_\lambda}\big),
\]
and \eqref{eq:sumup} gives with a number $c_8>0$ that does not depend on $k$, $\rho$ and $g$
\[
 E(\rho)-m_0\rho\ge\big(c_8\min(g,1)-Ca_k\big)\rho-o(1)\qquad(L\to\infty).
\]
We let $L\to\infty$ and then $k\to\infty$, for a fixed $U$. \emph{We know nothing about the size of $g$. It is a fixed number for a fixed $U$, and all other constants have been chosen before without using it. Only $k$ depends on it.} So $E(\rho)/\rho-m_0\ge c_8\min(g,1)$ for all $0<\rho\le\rho_0$. For $\rho\to0$ the left side goes to zero by the definition of $m_0$. Hence $g=0$, so $m=m_0$, and $p=0$ by \eqref{eq:p}. So $E(\rho_0)=m_0\rho_0$. Since $E$ is convex, $E(0)=0$ and $E(\rho)\ge m_0\rho$, we have $E(\rho)=m_0\rho$ on $[0,\rho_0]$. In the original units this is the claim with $m_U=R^{-2}m_0$.
\end{proof}
\begin{corollary}\label{cor:space}
Let $U\ge U_\nu$, and let $f$ be states with charges $h$, $0\le h/V\le\rho_0$, and with $\cE_\Lambda(f)=o(1)V$. Then for every fixed $k$
\[
 \E\big[\Pay+\sJ_{s_\lambda}\big]\le C_{b,s_1,M}\big(a_kh+o(1)V\big)\qquad(L\to\infty) .
\]
If $\Pay_{3B}=0$ for a block $B$ of level $k$ with the label $n$, then all cubes in $B$ are void.
\end{corollary}
\begin{proof}
The first claim is \eqref{eq:sumup}. By \eqref{eq:kinds} $B$ contains a cube of $\sfN$. If $B$ contains a cube of $\sfF\cup\sfM$ too, or a cube of $\sfO$, then $\Pay_B>0$.
\end{proof}

\section{The Hubbard model}\label{sec:hubbard}
\begin{proof}[Proof of Theorem~\ref{thm:main}]
Let $U$ be large. By Lemma~\ref{lem:circuit} $YHY^*$ belongs to the class of Section~\ref{sec:class} with $\varepsilon=C/U$, and $Y$ conserves the number of the electrons. So the function $E(\rho)$ is $R^{d+2}$ times the limit of $(E_h-E_0+2dh)/N$ at $\delta=\rho R^{-d}$, that is, $E(\rho)=R^{d+2}e_U(\rho R^{-d})$. Theorem~\ref{thm:zero} is the claim, with $m_U=R^{-2}m_0$.
\end{proof}
\begin{proof}[Proof of Corollary~\ref{cor:ends}]
By \cite[Theorem 1.1]{V} $m_0\to\kappa_d$ as $U\to\infty$, which is the first claim. Theorem~\ref{thm:main} for every small $\nu$ gives $\liminf R^d\delta_U\ge\rho_*$. Assume that $R^d\delta_U\ge c>\rho_*$ for a sequence $U\to\infty$. Then $e_U$ is linear on $[0,cR^{-d}]$, which contradicts \cite[Corollary 1.2]{L}.
\end{proof}

\subsection{The ground states in space}\label{sec:space}
\begin{proof}[Proof of Theorem~\ref{thm:space}]
We may assume that $\nu$ is small and $\varepsilon\le\nu$. We use the constructions with $b=\nu/8$ and fix $s_1$ and $M$. $C'$ denotes constants that depend on $d$, $\nu$, $s_1$, $M$, but not on $U$, $\varepsilon$ and $\ell$. By Theorem~\ref{thm:zero} $E(\rho)=m_0\rho$ on $[0,\rho_0]$. The convergence of the energies per volume is uniform on this interval, so for the ground states $\Psi$ of $H$ with $h\le\rho_0V$ the states $f=Y\Psi$ satisfy
\begin{equation}\label{eq:ground}
 \cE_\Lambda(f)=o(1)V\qquad(L\to\infty),\text{ uniformly in $h$.}
\end{equation}
In the following only \eqref{eq:ground} is used, and not that $\Psi$ is a ground state.

\emph{Step 1, the scales.} As in \cite[Section 9.2]{M}, for every sufficiently large $\ell'$ there are a number $k$ of levels and a sequence with $\ell_k\in[\ell',2\ell']$. Let $\ell=\ell_k$. Then $a_k\ell^d$ is as small as we like if $\ell'$ is large, with a bound that does not depend on $U$. In fact, $a_k$ depends only on $k$, $\ell_k$ and the constants that have been fixed, and $a_k\ell_k^q\to0$ for every $q$ by Proposition~\ref{prop:chain}, for every sequence that is allowed there. If $L/R$ is not a multiple of $4\ell$, we cut the torus open to a box and put $\Psi$ into a torus of a side $L'$, $L\le L'\le L+C\ell R$, where $L'/R$ is a multiple of $4\ell$. The new sites get an antiferromagnet without holes. The energy changes by at most $C_U\ell L^{d-1}=o(V)$, so \eqref{eq:ground} holds for the new state and the transformation $Y$ of the larger torus. The blocks that meet the new sites have a fraction that goes to zero as $L\to\infty$.

\emph{Step 2, the real holes.} Let the blocks of level $k$ be given, with any translation. By Corollary~\ref{cor:space}
\begin{equation}\label{eq:payspace}
 \E\big[\Pay+\sJ_{s_\lambda}\big]\le C'\big(a_k+o(1)\big)V .
\end{equation}
If $\Pay_{3B}>0$, then $\Pay_{3B}\ge s_1^{-d}$. So the expected number of the blocks $B$ of level $k$ with $\Pay_{3B}>0$ is at most $C'(a_k+o(1))V$, and this is as small a fraction of all blocks as we like, if $\ell'$ and $L$ are large. Every other block has the label $f$, so $u_B\ge1-2b=1-\frac\nu4$, or all its cubes are void. By \eqref{eq:voidholes}, and since $s_\lambda\ge s_1^{-d-2}$ on the void cubes,
\[
 \E\sum_{Q\in\sfV}n_Q\le C'\,\E\big[\Pay+\sJ_{s_\lambda}\big]\le C'\big(a_k+o(1)\big)V .
\]
So the expected number of the blocks that consist of void cubes and have $u_B\ge\frac\varepsilon8$ is at most $\frac{C'}{\varepsilon\ell^d}(a_k+o(1))V$. We conclude: for large $\ell'$ and $L$ the expected fraction of the blocks with
\begin{equation}\label{eq:gap}
 \frac\varepsilon8<u_B<1-\frac\nu4
\end{equation}
is at most $\frac\varepsilon8$. Here $u_B=n_B/(\rho_*\ell^d)$ is the scaled number of the real holes. \emph{In the blocks that are not full there are nearly no real holes at all, not only few.}

\emph{Step 3, from the real holes to the charge.} Let $N_B=\sum_x\chi_B(x)^2q_x$. For every configuration $X$ and every matching $\pi$ of $X$ this is the sum of $\chi_B^2$ over the marks plus the sum of $\chi_B(x)^2-\chi_B(y)^2$ over the pairs $(x,y)$. So
\begin{equation}\label{eq:chargeholes}
 \abs{N_B(X)-n_B(X)}\le\E_X\sum_{(x,y)\in\pi}\abs{\chi_B(x)^2-\chi_B(y)^2} .
\end{equation}
Let $\eta=\ell^{-1/2}$. We call a pair \emph{far}, if $\abs{x-y}\ge\eta\ell R$. For a pair that is not far the term for $B$ is zero, unless $x$ has a distance of at most $(\eta\ell+s_1)R$ from the boundary of $B$. In the mean over the translations of the blocks these pairs contribute to the sum over all $B$ at most $C(\eta+\frac{s_1}\ell)$ times the number of all pairs, which is at most $\langle D_\Lambda\rangle_f\le CV$ by \cite[(3.3)]{M}. For the far pairs we use Proposition~\ref{prop:clean} with $\sm=0$ and
\[
 \sP(x,y)=\frac12\min\Big\{1,\Big(\frac{1+\abs{x-y}}{1+\eta\ell R}\Big)^{d+1}\Big\},\qquad\bs=\frac12\big(1+\eta\ell R\big)^{-d-1} .
\]
(S1) is empty, (S2) holds because $1+\abs{x'-y'}\le(1+\abs{x-y})(1+\abs{x-x'})(1+\abs{y-y'})$, and (S3) because $\sP\ge\bs$ everywhere and $\bs$ is constant. The constants do not depend on $\ell$. A far pair has $\sP=\frac12$ up to a constant factor, and $\sM(X)\ge\frac12\E\abs{D(S_0)}$. So with \eqref{eq:zero} and $\sum_xp_X(x)\le N$ the mean number of the far pairs is at most
\[
 \frac CU\Big(o(1)R^{-2}V+\varepsilon_UJ\,\bs N\Big)\le o(1)V+\frac{C}{(\eta\ell)^{d+1}}V ,
\]
where $\varepsilon_U=C/U$ is the number $\varepsilon$ in (Z2). Each far pair contributes at most $2$ to the sum over $B$. Together, in the mean over the translations and for the state $f$
\[
 \E\sum_B\abs{N_B-n_B}\le\big(C'\ell^{-1/2}+o(1)\big)V .
\]
So for large $\ell'$ and $L$, the expected fraction of the blocks with $\abs{N_B-n_B}\ge\frac\varepsilon8\rho_*\ell^d$ is, in the mean over the translations, at most $\frac{\varepsilon^2}{64}$. For a part of at least $1-\frac\varepsilon8$ of all translations it is at most $\frac\varepsilon8$. Since $n_B\ge0$, for these translations the expected fraction of the blocks with $N_B/(\rho_*\ell^d)<-\frac\varepsilon4$ or $\frac\varepsilon4<N_B/(\rho_*\ell^d)<1-\frac{3\nu}8$ is for $f$ at most $\frac\varepsilon4$.

\emph{Step 4, the charges in $\Psi$.} The law of $N_B$ in $f=Y\Psi$ is the law of $Y^*N_BY$ in $\Psi$. The function $\chi_B^2$ is constant except for a layer of the width $\frac12s_1$, and it changes along a bond by at most $C/(s_1R)$. So by \eqref{eq:transformed}
\[
 \norm{Y^*N_BY-N_B}\le\frac CU\cdot\frac1{s_1R}\cdot s_1R\,(\ell R)^{d-1}\le CR^{-3}\ell^{d-1} .
\]
Let $\chi$ be a smooth function on $\mathbb R$ with $0\le\chi\le1$, that is $1$ on $(-\infty,-\frac\varepsilon2]$ and on $[\frac\varepsilon2,1-\frac\nu2]$, and $0$ on $[-\frac\varepsilon4,\frac\varepsilon4]$ and on $[1-\frac{3\nu}8,\infty)$. By the formula with the Fourier transform of the derivative of $\chi$ the norm of $\chi(Y^*N_BY/(\rho_*\ell^d))-\chi(N_B/(\rho_*\ell^d))$ is at most $C_{\nu,\varepsilon}/\ell$. So for large $\ell'$ and for the translations of Step 3 the expected fraction of the blocks with $N_B/(\rho_*\ell^d)\le-\frac\varepsilon2$ or $\frac\varepsilon2\le N_B/(\rho_*\ell^d)\le1-\frac\nu2$ is for $\Psi$ at most $\frac{3\varepsilon}8$.

\emph{Step 5, sharp cubes.} The number of the missing electrons in $B$ differs from $N_B$ by at most the number of the empty and of the doubly occupied sites at a distance of at most $s_1$ from the boundary of $B$. In the mean over the translations the sum of these numbers over $B$ is at most $\frac{Cs_1}\ell(h+2\langle D_\Lambda\rangle_\Psi)\le\frac{Cs_1}\ell V$, as in \cite[Section 9.2, Step 4]{M}. So for large $\ell'$ there is a translation with the property of Step 3 for which the expected fraction of the blocks with a difference larger than $\frac\varepsilon2\rho_*\ell^d$ is at most $\frac\varepsilon8$. For all other blocks, if the number of the missing electrons is less than $-\varepsilon\rho_*\ell^d$, then $N_B/(\rho_*\ell^d)\le-\frac\varepsilon2$, and if it lies between $\varepsilon\rho_*\ell^d$ and $(1-\nu)\rho_*\ell^d$, then $\frac\varepsilon2\le N_B/(\rho_*\ell^d)\le1-\frac\nu2$. So the expected fraction of these blocks is at most $\frac\varepsilon2$. If the torus has been enlarged, we leave out the blocks that meet the new sites, and the fraction increases by at most $o(1)$. This proves the first claim.

\emph{The fraction of the full cubes.} The sum of the $n_B$ over all blocks is $h$. By \eqref{eq:payspace} the cubes of $\sfM\cup\sfO\cup\sfV$ contain at most $C'(a_k+o(1))V$ real holes in the mean. The cubes of $\sfF$ in a block contain at most $3\rho_*\ell^d$ real holes, and the blocks with $\Pay_{3B}>0$ have been counted in Step 2. So for $f$ and large $\ell'$ and $L$ the expected fraction of the blocks with $u_B\ge1-\frac\nu4$ is at least $\frac h{3\rho_*V}-\frac\varepsilon8$. For the translations of Step 3 the expected fraction of the blocks with $N_B\ge(1-\frac{3\nu}8)\rho_*\ell^d$ is at least $\frac h{3\rho_*V}-\frac\varepsilon4$. We use Step 4 with a smooth function that is $0$ on $(-\infty,1-\frac\nu2]$ and $1$ on $[1-\frac{3\nu}8,\infty)$. So for $\Psi$ the expected fraction of the blocks with $N_B\ge(1-\frac\nu2)\rho_*\ell^d$ is at least $\frac h{3\rho_*V}-\frac{3\varepsilon}8$. By Step 5 in all but an expected fraction $\frac\varepsilon8$ of them at least $(1-\nu)\rho_*\ell^d$ electrons are missing. This proves the second claim.
\end{proof}

\enlargethispage{2\baselineskip}
\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

\end{document}